\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\JJ}{\mathcal J}
\newcommand{\FF}{\mathcal F}
\newcommand{\EE}{\mathcal E}
\newcommand{\pg}{p_g}
\newcommand{\len}{\operatorname{length}}
\newcommand{\edim}{\operatorname{edim}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\E}{\mathbb E}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\fr}[1]{\left\{#1\right\}}
\newcommand{\dd}{\,\mathrm d}

\title[Durfee inequalities for complete intersections]{Durfee inequalities for complete intersections}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 23, 2026}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\wt}{wt}
\hypersetup{pdftitle={Durfee inequalities for complete intersections},
 pdfauthor={Qiyue Tang}}
\begin{document}
\begin{abstract}
We prove that the Milnor number $\mu$ and geometric genus $\pg$
of every singular isolated complete intersection surface satisfy
$\mu>4\pg$, with a stronger bound in each fixed embedding codimension.
In minimal embedding codimension two, we prove $\mu>5\pg$.
The codimension-one case recovers the strong Durfee inequality
for isolated surface hypersurface singularities proved in Jihao Liu's
preprint. For singular positive-weight quasihomogeneous
isolated complete intersections of minimal embedding codimension two
and dimension $n\geq3$, we prove
$\mu>C_{n,2}\pg$, where
$C_{n,2}=(n+1)(n+2)!/(2^{n+2}-2)$.
\end{abstract}
\maketitle

\section{Introduction}

Let $(X,0)$ be an isolated complete intersection singularity (ICIS)
over $\C$ of dimension $n\geq2$. Write $\edim(X)$ and $\mult(X)$
for its embedding dimension and Hilbert--Samuel multiplicity,
respectively. Let $r=\edim(X)-n$ be its minimal embedding
codimension, and put $N=n+r$. Its Milnor number is
\[
 \mu(X)=\dim_{\C}\widetilde H^n(F;\C),
\]
where $F$ is a Milnor fibre. If $\pi:Y\to X$ is a resolution,
its geometric genus is
\[
 \pg(X)=\dim_{\C}(R^{n-1}\pi_*\OO_Y)_0.
\]
These invariants compare the topology of a smoothing with the
cohomology of a resolution.

Durfee's work on the signature of surface smoothings
\cite{Durfee} gives the relation
\begin{equation}\label{eq:signature}
 2\pg=\mu_++\mu_0,\qquad
 \mu=\mu_++\mu_0+\mu_-,\qquad
 4\pg=\mu+\sigma+\mu_0
\end{equation}
for complete intersection surfaces. Here $\mu_+,\mu_0,\mu_-$
are the positive, zero, and negative indices of the Milnor
intersection form, and $\sigma=\mu_+-\mu_-$.
The weak signature conjecture asks for $\sigma\leq0$, equivalently
$4\pg\leq\mu+\mu_0$. Durfee also proposed $6\pg\leq\mu$ for
complete intersection surfaces, with equality only in the smooth
case \cite[Conjecture 5.3]{Durfee}. The distinction between a
signature bound and a bound involving $\mu$ and $\pg$ alone is
governed by the nullity $\mu_0$.

Several early results established stronger estimates for special
classes of hypersurfaces. For weighted homogeneous surface
hypersurfaces, Xu and Yau proved
\begin{equation}\label{eq:xuyau-history}
 6\pg\leq\mu-\mult(X)+1,
\end{equation}
with equality precisely for germs analytically equivalent to
homogeneous ones \cite[Theorem A]{XuYau93}. Tomari proved
$8\pg<\mu$ for isolated hypersurface double points
\cite{Tomari93}, and Melle--Hern\'andez proved the Durfee
inequality for absolutely isolated surface hypersurfaces
\cite{MelleHernandez00}. In higher dimensions, Yau and Zhang
proved
\begin{equation}\label{eq:factorial-history}
 (n+1)!\pg<\mu
\end{equation}
for every singular weighted homogeneous hypersurface of dimension
$n\geq2$ \cite[Theorem 1.2]{YauZhang06}. Their proof uses an
upper bound for the number of positive lattice points in a real
simplex.

Complete intersections of higher codimension require different
constants. Kerner and N\'emethi constructed homogeneous complete
intersection surfaces for which $6\pg>\mu$
\cite{KNcounter}. Their subsequent work introduced the constants
\begin{equation}\label{eq:general-constant}
 C_{n,r}=
 \frac{\binom{n+r-1}{n}(n+r)!}{r!\,S(n+r,r)},
\end{equation}
where $S(k,r)$ is the second Stirling number, the number of
partitions of a $k$-element set into $r$ nonempty subsets.
They proved $C_{n,r}\pg\leq\mu$ for homogeneous complete
intersections of arbitrary multidegree when $n>2$
\cite[Theorem 3.1]{KNcorrected}. For fixed $n$, these constants
decrease from $C_{n,1}=(n+1)!$ to $2^n$ as $r$ increases.
For complete intersections of equal degree tending to infinity,
the quotient $\mu/\pg$ tends to $C_{n,r}$; this explains the
change from the hypersurface coefficient. Kerner and N\'emethi
later proved the strict corrected inequality for Newton-nondegenerate
complete intersections whose Newton diagrams are convenient and
sufficiently large, for $r=1$, $n\geq2$, and for $r>1$, $n>2$
\cite[Theorem 1.1]{KN17}.

For surfaces, Kerner and N\'emethi proposed the strict geometric
inequality
\begin{equation}\label{eq:geometric-four}
 4\pg<\mu
\end{equation}
in every codimension, and proved it for homogeneous complete
intersections \cite[Introduction and \S5]{KNcorrected}.
Their homogeneous formulas also show that the formal surface
coefficient $C_{2,r}$ can fail when $r>1$. Section~\ref{sec:surfaceconstant}
gives an intersection of two quintics with $\mu=1024$ and
$\pg=200$, for which $\mu<(36/7)\pg=C_{2,2}\pg$.

The weak signature problem has a different history.
Koll\'ar and N\'emethi proved it for arbitrary isolated
hypersurface surfaces \cite{KollarNemethi}. Enokizono used
slope inequalities for curve fibrations to obtain bounds with
an exceptional-set correction for hypersurfaces
\cite{EnokizonoPlane} and complete intersections
\cite{Enokizono}. In the latter case, let $E_{\min}$ be the reduced
exceptional set of the minimal resolution and let $\chi_{\mathrm{top}}$
denote topological Euler characteristic. The bound is
\begin{equation}\label{eq:enokizono-intro}
 \frac{12(N-1)}{3N-5}\pg(X)
 \leq\mu(X)+1-\chi_{\mathrm{top}}(E_{\min}),
 \qquad N=\edim(X).
\end{equation}
This proves the weak signature conjecture for all isolated
complete intersection surfaces. The correction in
\eqref{eq:enokizono-intro} depends on the topology of the
exceptional set. We control it by applying the inequality to
finite covers of a fixed germ.

Recent work of Fu, Yau, and Zuo \cite{FuYauZuo} concerns
the Yau multiplicity refinement for weighted homogeneous
hypersurfaces. Liu's preprint \cite{Liu} gives a proof of the
strong Durfee conjecture for isolated surface hypersurface
singularities. The covering estimate here recovers Liu's inequality
in codimension one (Corollary~\ref{cor:hypersurface}). In higher
codimension, the covering estimate is combined with a polar bound.
For the higher-dimensional result, we use the positive-weight
codimension-two argument of \cite{Tang}.

\begin{theoremA}
Let $(X,0)$ be a singular isolated complete intersection surface
over $\C$, of minimal embedding codimension $r\geq1$. Then
\begin{equation}\label{eq:main-beta}
 \mu(X)>
 \left(4+\frac{16}{3(r+1)^2-4}\right)\pg(X).
\end{equation}
In particular, $\mu(X)>4\pg(X)$ for every $r$.
\end{theoremA}

\begin{theoremB}
Let $(X,0)$ be a singular isolated complete intersection surface
over $\C$ of minimal embedding codimension two. Then
\begin{equation}\label{eq:main-five}
 \mu(X)>5\pg(X).
\end{equation}
\end{theoremB}

Theorems A and B apply to arbitrary complex analytic complete
intersection surfaces. Their inequalities are strict also when
$\pg=0$. For the higher-dimensional statement, the
codimension-two constant is
\begin{equation}\label{eq:constant}
 C_{n,2}=\frac{(n+1)(n+2)!}{2^{n+2}-2},\qquad n\geq3.
\end{equation}
In particular, $C_{3,2}=16$ and $C_{4,2}=1800/31$.

\begin{theoremC}
Let $(X,0)$ be a singular positive-weight quasihomogeneous
isolated complete intersection over $\C$, of dimension $n\geq3$
and minimal embedding codimension two. Then
\begin{equation}\label{eq:main-high}
 \mu(X)>C_{n,2}\pg(X).
\end{equation}
For $n=3$, one has $\mu(X)\geq16\pg(X)+1$.
\end{theoremC}

The surface proof combines two comparisons. A canonical
filtration records the extension of weighted canonical forms
to a resolution. Its exact difference under a general linear
section permits the calculation of the geometric genera of
coordinate root covers. The first Betti numbers of their links
grow more slowly than their covering degrees, so
\eqref{eq:enokizono-intro} yields a numerical comparison
involving the Milnor number of a general curve section.
A second comparison comes from the directional Jacobian.
Principalizing its maximal-minor ideal and applying Hilbert--Burch and
Riemann--Roch expresses a polar length as an intersection
number. Negative definiteness then gives a quadratic bound
in the same sectional data. Combining these bounds proves
Theorems A and B.

For Theorem C, a finite graded Artin quotient and its
Gorenstein symmetry bound the geometric genus by a convex
integral. The Greuel--Hamm formula gives the Milnor number as
a divided difference. When the larger equation degree is at
least twice the largest weight, the comparison reduces to a
product in the weights and a shifted uniform moment. In the
complementary range, isolation supplies two coefficient
coordinates, and a midpoint identity controls a simplex
count. Separate concavity gives the endpoint estimates
needed in dimensions three and four.

Section~\ref{sec:duality} gives the canonical quotient formula
used in both arguments. Sections~\ref{sec:canonical}--\ref{sec:conclusion}
prove the surface estimates. Sections~\ref{sec:formulas}--\ref{sec:three}
prove Theorem C, retaining the stronger bounds in the two
degree ranges. The last section computes the quintic example.

\section{The canonical quotient}\label{sec:duality}

We work on small Stein representatives of complex analytic germs.
Resolutions and principalizations are chosen projective over the
representative and are isomorphisms away from the singular point.
An isolated complete intersection of dimension $n\geq2$ is
Cohen--Macaulay and regular in codimension one, hence normal.
Its canonical module is invertible. For a normal Cohen--Macaulay
germ, write $\omega_X$ for its canonical module; on a smooth
resolution $Y$, the sheaf $\omega_Y$ consists of top differential
forms. Choose a canonical divisor $K_Y$ with
$\OO_Y(K_Y)\simeq\omega_Y$. The notation $\len$ means module length, equal here to
complex vector-space dimension for finite-length modules.
Floors and fractional parts of divisors are taken coefficientwise.
For a formal series $G(t)$, write $[t^k]G(t)$ for its coefficient of
$t^k$. An empty sum is zero and an empty product is one; we take
$\binom mj=0$ for integers $j>m\geq0$.
We will use the following formula in both parts of the proof.

\begin{lemma}\label{lem:duality}
Let $\pi:Y\to X$ be a projective resolution of a normal
Cohen--Macaulay isolated complex singularity of dimension $n\ge2$,
isomorphic away from the singular point. Then
\[
 \dim_{\C}(\omega_X/\pi_*\omega_{Y})_0=\pg.
\]
\end{lemma}
\begin{proof}
Normality gives $\pi_*\OO_{Y}=\OO_X$. Write $\mathbf R\pi_*$ for the derived direct image, $\mathbf R\mathcal{H}om$ for derived sheaf Hom, and $\mathcal H^i$ for the $i$th cohomology sheaf of a complex. Let $T$ be the mapping cone of the natural morphism $\OO_X\to \mathbf R\pi_*\OO_{Y}$, so that this morphism extends to a distinguished triangle with third object $T$. Its cohomology sheaves are
\[
 \mathcal H^i(T)=\mathrm R^i\pi_*\OO_{Y}\quad(1\le i\le n-1),
\]
and are supported at the singular point. The upper bound on $i$ follows from the bound $n-1$ on the dimension of a resolution fibre.

Let $\mathbb D$ denote Matlis duality on finite-length modules over the Cohen--Macaulay local ring. Local duality gives, for such a module $V$,
\[
 \Ext^j(V,\omega_X)=0\quad(j\ne n),\qquad
 \Ext^n(V,\omega_X)=\mathbb D(V).
\]
Matlis duality preserves finite length. The spectral sequence computing the derived Hom of $T$ therefore has only one nonzero row. Its terms in degrees zero and one are
\[
\mathcal H^0\mathbf R\mathcal{H}om(T,\omega_X)=0,\qquad
\mathcal H^1\mathbf R\mathcal{H}om(T,\omega_X)
=\mathbb D(\mathrm R^{n-1}\pi_*\OO_{Y}).
\]
Our shift convention is $\mathcal H^i(C[n])=\mathcal H^{i+n}(C)$
for a complex $C$. Proper Grothendieck duality, with dualizing
complexes $\omega_X[n]$ and $\omega_{Y}[n]$, yields
\[
\mathbf R\mathcal{H}om(\mathbf R\pi_*\OO_{Y},\omega_X)
\simeq \mathbf R\pi_*\omega_{Y}.
\]
Grauert--Riemenschneider vanishing makes the positive-degree cohomology on the right zero. Applying $\mathbf R\mathcal{H}om(-,\omega_X)$ to the defining triangle for $T$ gives
\[
0\longrightarrow\pi_*\omega_{Y}\longrightarrow\omega_X
\longrightarrow \mathbb D(\mathrm R^{n-1}\pi_*\OO_{Y})\longrightarrow0.
\]
Taking lengths proves the assertion. The duality inputs are as in \cite{RamisRugetVerdier,Hartshorne}; the vanishing input is Grauert--Riemenschneider vanishing for a projective resolution in characteristic zero \cite{GR}.
\end{proof}

\section{The canonical filtration and a general section}\label{sec:canonical}

In Sections~\ref{sec:canonical}--\ref{sec:conclusion}, take $n=2$,
so $N=r+2$, and let $X$ be a singular isolated complete intersection
surface. The exceptional fibre of a resolution is a proper curve.

\subsection{Conventions and standard inputs}
A general linear section is a reduced complete intersection
curve, and two general linear sections form a parameter ideal of
colength $e=\mult(X)$.

We use three standard results, in the following forms. The
L\^e--Greuel formula \cite[Corollary 5.5]{Greuel} says that if $A=(F=0)$
is a positive-dimensional ICIS and $h$ cuts an ICIS of one lower
dimension, then
\begin{equation}\label{eq:LG}
 \mu(A)+\mu(A\cap(h=0))
 =\len\frac{\OO_A}{I_{q+1}(\operatorname{Jac}(F,h))},
\end{equation}
where $q$ is the codimension of $A$ and $I_{q+1}$ denotes the ideal of
maximal minors. For the zero-dimensional section we use the convention
$\mu(A\cap(h=0))=\len\OO_{A\cap(h=0)}-1$.

Grauert--Riemenschneider vanishing gives
$R^i\pi_*\omega_Y=0$ for $i>0$ \cite{GR}. We also use relative
Kawamata--Viehweg vanishing for a projective morphism of complex analytic
spaces \cite[Theorem 3.7]{Nakayama}. In the form needed here, if $B$ is
a simple normal crossing real divisor with coefficients in $[0,1)$,
$L$ is a Cartier divisor, and $L-(K_Y+B)$ is relatively nef and big, then
\begin{equation}\label{eq:relative-KV}
 R^i\pi_*\OO_Y(L)=0\quad(i>0).
\end{equation}
It is enough below to apply this statement to rational coefficients;
on each bounded parameter interval, the rounded divisors are locally
constant between finitely many rational walls.

\subsection{Canonical colengths}
Let $\mm_X$ be the ideal sheaf of the origin. Choose a resolution
$\pi:Y\to X$, isomorphic outside $0$, such that
\[
 \mm_X\OO_Y=\OO_Y(-D),
\]
where $D$ is an effective exceptional divisor with simple normal
crossing support. The line bundle $\OO_Y(-D)$ is generated by the
pullbacks of generators of $\mm_X$. In particular, $-D$ is
$\pi$-nef. For $t\geq0$, put
\begin{equation}\label{eq:JH}
 \JJ_X(t)=\pi_*\omega_Y(-\fl{tD})\subseteq\omega_X,
 \qquad H_X(t)=\len(\omega_X/\JJ_X(t)).
\end{equation}
The quotient has finite length because $D$ is exceptional and $X$ is
smooth away from the origin. The function $H_X$ is nondecreasing and
is a bounded step function on every compact interval.

\begin{lemma}\label{lem:canonical-genus}
One has $H_X(0)=\pg(X)$. Moreover, $\JJ_X(t)$ and $H_X(t)$ are
independent of the chosen principalizing resolution.
\end{lemma}

\begin{proof}
At $t=0$, Lemma~\ref{lem:duality} gives
$H_X(0)=\pg(X)$.

For independence, take generators $g_1,\ldots,g_s$ of $\mm_X$ and
write $|\mm_X|^2=\sum|g_i|^2$ on $X\setminus\{0\}$.
A meromorphic canonical form $\eta\in\omega_X$ belongs to
$\JJ_X(t)$ exactly when
\begin{equation}\label{eq:weighted-L2}
 \int_{X\setminus\{0\}}\eta\wedge\overline\eta\,
 |\mm_X|^{-2t}<\infty
\end{equation}
locally, with the harmless constant making the integrand positive
understood. Indeed, on a principalizing chart the squared norm
$|\mm_X|^2$ is comparable to $|z_1|^{2m_1}|z_2|^{2m_2}$, where
$D=m_1(z_1=0)+m_2(z_2=0)$. A coefficient of order $k_i\in\Z$
in the $z_i$ direction is integrable precisely when
$k_i-tm_i>-1$, equivalently $k_i\geq\fl{tm_i}$.
These are exactly the conditions defining
$\omega_Y(-\fl{tD})$. The criterion is intrinsic and is unchanged
on a further resolution.
\end{proof}

Define
\begin{equation}\label{eq:V}
 V=\int_0^1H_X(v)\dd v.
\end{equation}
Lemma~\ref{lem:canonical-genus} and monotonicity give
\begin{equation}\label{eq:V-pg}
 V\geq H_X(0)=\pg(X).
\end{equation}

\begin{lemma}\label{lem:local-vanishing}
For every $t\geq0$,
\[
 R^i\pi_*\omega_Y(-\fl{tD})=0\qquad(i>0).
\]
\end{lemma}

\begin{proof}
For rational $t>0$, use \eqref{eq:relative-KV} with
$L=K_Y-\fl{tD}$ and $B=\fr{tD}$. Then
\[
 L-(K_Y+B)=-tD.
\]
This divisor is relatively nef. It is relatively big because $\pi$ is
birational: its restriction to a sufficiently general, zero-dimensional fibre is
big. All coefficients of $B$ are less than one and its support has
simple normal crossings. At $t=0$ use Grauert--Riemenschneider
vanishing. For real $t$, choose a nonnegative rational number with the
same coefficientwise floor on the finitely many components of $D$.
\end{proof}

\subsection{The exact difference formula}
Let $l$ be a sufficiently general linear form, let
$C=X\cap(l=0)$, put $\mu_1=\mu(C)$, and let $C'$ be
its strict transform on $Y$.
After shrinking, $C'$ is smooth, its map $\nu:C'\to C$ is the
normalization, and it meets the exceptional divisor transversely at
smooth points of its support. Moreover,
\begin{equation}\label{eq:pullback-section}
 \operatorname{div}(l\circ\pi)=C'+D.
\end{equation}
These assertions follow from Bertini applied to the pullbacks of linear
forms, which generate the line bundle $\OO_Y(-D)$. We may impose them together with any finite set
of further general-position conditions.

For this reduced complete intersection curve set
\begin{equation}\label{eq:curve-filtration}
 \JJ_C(t)=\nu_*\omega_{C'}(-\fl{tD|_{C'}}),\qquad
 H_C(t)=\len(\omega_C/\JJ_C(t)).
\end{equation}
Transversality ensures that restricting $\fl{tD}$ to $C'$ gives
$\fl{tD|_{C'}}$.

\begin{proposition}\label{prop:adjunction}
For every $t\geq0$,
\begin{equation}\label{eq:finite-difference}
 H_X(t+1)-H_X(t)=H_C(t).
\end{equation}
\end{proposition}

\begin{proof}
Write $B_t=\fl{tD}$. The residue sequence on $Y$ is
\[
 0\longrightarrow\omega_Y(-B_t)
 \longrightarrow\omega_Y(C'-B_t)
 \longrightarrow\omega_{C'}(-B_t|_{C'})\longrightarrow0.
\]
By \eqref{eq:pullback-section}, multiplication by $l$ identifies the
middle sheaf with $\omega_Y(-D-B_t)$. Since
$D+B_t=\fl{(t+1)D}$, Lemma~\ref{lem:local-vanishing} gives
the exact sequence
\begin{equation}\label{eq:adjoint-sequence}
 0\longrightarrow\JJ_X(t)\xrightarrow{\ \cdot l\ }
 \JJ_X(t+1)\longrightarrow\JJ_C(t)\longrightarrow0.
\end{equation}
The residue morphism agrees on the smooth locus with ordinary
Gorenstein adjunction. Thus \eqref{eq:adjoint-sequence} maps into
\[
 0\longrightarrow\omega_X\xrightarrow{\ \cdot l\ }
 \omega_X\longrightarrow\omega_C\longrightarrow0.
\]
All three vertical maps are the natural injections. The snake lemma
therefore gives
\[
 0\longrightarrow\omega_X/\JJ_X(t)
 \xrightarrow{\ \cdot l\ }\omega_X/\JJ_X(t+1)
 \longrightarrow\omega_C/\JJ_C(t)\longrightarrow0.
\]
Taking lengths proves \eqref{eq:finite-difference}.
\end{proof}

Set $\delta_C=\len(\nu_*\OO_{C'}/\OO_C)$.
Let $\rho$ be the number of normalization branches of $C$, and let
$b_j\geq1$ be the order of $\mm_X$ on branch $j$. Then
\begin{equation}\label{eq:curve-numbers}
 \sum_{j=1}^{\rho}b_j=e,\qquad
 \mu_1=2\delta_C-\rho+1,\qquad J=\sum_{j=1}^{\rho}\frac1{b_j}>0.
\end{equation}
The first equality follows by intersecting $C$ with a second general
linear form; its colength is $e$ and equals the sum of the branch
orders. The second is the Milnor formula for reduced complete
intersection curves \cite{BuchweitzGreuel}.

\begin{lemma}\label{lem:curve-H}
For every $t\geq0$,
\begin{equation}\label{eq:curve-H}
 H_C(t)=\delta_C+\sum_{j=1}^{\rho}\fl{b_jt}.
\end{equation}
Consequently, $H_C(t+1)-H_C(t)=e$.
\end{lemma}

\begin{proof}
Apply $\Hom_{\OO_C}(-,\omega_C)$ to the normalization sequence
\[
 0\longrightarrow\OO_C\longrightarrow\nu_*\OO_{C'}
 \longrightarrow\nu_*\OO_{C'}/\OO_C\longrightarrow0.
\]
The finite-length quotient has zero Hom into the depth-one module
$\omega_C$.
The module $\nu_*\OO_{C'}$ is maximal Cohen--Macaulay, so its
first Ext into $\omega_C$ vanishes. Finite duality and the resulting
long exact sequence give
\[
 0\longrightarrow\nu_*\omega_{C'}\longrightarrow\omega_C
 \longrightarrow
 \Ext^1_{\OO_C}(\nu_*\OO_{C'}/\OO_C,\omega_C)
 \longrightarrow0.
\]
One-dimensional local duality identifies the last module with the
Matlis dual of $\nu_*\OO_{C'}/\OO_C$, of length $\delta_C$.
On a smooth branch, twisting the canonical module down by
$\fl{b_jt}$ times its closed point adds colength $\fl{b_jt}$.
Sum over the branches to obtain \eqref{eq:curve-H}. The final
assertion follows because each $b_j$ is an integer.
\end{proof}

Combining Proposition~\ref{prop:adjunction} and
Lemma~\ref{lem:curve-H}, for $k\in\Z_{\geq0}$ and $0\leq v<1$ we obtain
\begin{equation}\label{eq:unit-cell}
 H_X(k+v)=H_X(v)+kH_C(v)+\frac e2k(k-1).
\end{equation}
This equality includes all integral endpoints through the floor
convention in \eqref{eq:JH}.

\section{Coordinate root covers}\label{sec:cover}

Choose jointly general independent linear coordinates
$l_1,\ldots,l_N$ in a minimal embedding $(X,0)\subset(\C^N,0)$.
All their single sections have Milnor number $\mu_1$, and all pairs
have colength $e$. On a fixed principalizing resolution the divisors
of the $l_i$ have the form $D+C_i'$. We choose the strict transforms
$C_i'$ smooth and transverse to the exceptional divisor and to one
another, with their points on the exceptional fibre pairwise distinct.
These are finitely many open Bertini conditions. In a sufficiently
small representative, two distinct branch sections do not meet away
from $0$.

For an integer $d\geq2$ define
\begin{equation}\label{eq:root-cover}
 X_d=\{F(x)=0,\ u_i^d=l_i(x)\ (1\leq i\leq N)\},
 \qquad p_d:X_d\longrightarrow X,
\end{equation}
where $F=(F_1,\ldots,F_r)$ is a minimal defining regular sequence for $X$.

\begin{lemma}\label{lem:cover-geometry}
The germ $X_d$ is an isolated complete intersection surface of embedding
dimension $N$. The map $p_d$ is finite flat of degree $d^N$, and its
group of deck transformations off the branch locus is
$G_d=(\Z/d\Z)^N$.
\end{lemma}

\begin{proof}
Successively adjoining roots of the monic equations $u_i^d-l_i$ gives
a free $\OO_X$-module with basis
\[
 u_1^{a_1}\cdots u_N^{a_N},\qquad 0\leq a_i<d.
\]
Thus the degree and flatness assertions hold. Since the $l_i$ form
coordinates, eliminating the original variables realizes $X_d$ in
$\C^N_u$ with the $r$ equations $F(l^{-1}(u_1^d,\ldots,u_N^d))$.
They are a regular sequence: the dimension remains two under the
finite extension, and there are $r=N-2$ equations in a regular local
ring. They have no linear terms, so this is a minimal embedding.

Off the origin the base is smooth. At an unramified point the cover
is locally a disjoint union of smooth sheets. At a smooth point of a
single branch curve the local map is $(u,v)\mapsto(u^d,v)$, up to
unramified factors. The chosen branch curves have no other
intersections on the punctured representative. Hence $X_d$ is smooth
away from its closed point. It is generically reduced and
Cohen--Macaulay, so it is reduced; regularity in codimension one then
implies normality. A normal local ring is a domain. The independent
root multiplications therefore give the asserted full deck group.
The same argument applies to partial covers and their general curve
sections, with reducedness of the latter in place of normality.
\end{proof}

\subsection{The exact Milnor formula}

\begin{lemma}\label{lem:one-root}
Let $A=(F=0)$ be a positive-dimensional ICIS, and suppose that
$B=A\cap(h=0)$ is an ICIS of the expected dimension. If
$U=(F=0,h-u^d=0)$ is an ICIS, then
\begin{equation}\label{eq:one-root}
 \mu(U)=d\mu(A)+(d-1)\mu(B).
\end{equation}
For zero-dimensional $A$, the length of its root extension is
$d\len\OO_A$.
\end{lemma}

\begin{proof}
The section $u=0$ of $U$ is $B$. Apply \eqref{eq:LG} to $(U,u)$.
Expand the maximal minors of $\operatorname{Jac}(F,h-u^d,u)$
along the last row. The nonzero minors are, up to sign, exactly the
pullbacks of the maximal minors of $\operatorname{Jac}(F,h)$.
The corresponding quotient length on $U$ is therefore
$d(\mu(A)+\mu(B))$, because $\OO_U$ is free of rank $d$ over
$\OO_A$. Consequently,
$\mu(U)+\mu(B)=d(\mu(A)+\mu(B))$, which proves
\eqref{eq:one-root}. The zero-dimensional assertion is the same
finite-freeness statement applied to length.
\end{proof}

For a positive-dimensional ICIS $A$ write
$\chi_A=1+(-1)^{\dim A}\mu(A)$, the Euler characteristic of its
Milnor fibre. In dimension zero put $\chi_A=\len\OO_A$.
Lemma~\ref{lem:one-root} becomes
\[
 \chi_U=d\chi_A-(d-1)\chi_B
\]
in positive dimension. Iterating first on curve sections gives, for
$s$ roots,
\[
 \chi_{C,s}=d^s(1-\mu_1)-s(d-1)d^{s-1}e.
\]
Here a final zero-dimensional section is counted with its full scheme
length, multiplied by $d$ for each previous root. Iterating on the
surface and using this curve formula gives
\begin{equation}\label{eq:chi-cover}
 \chi_{X,s}=d^s(1+\mu)
 -s(d-1)d^{s-1}(1-\mu_1)
 +\binom{s}{2}(d-1)^2d^{s-2}e.
\end{equation}
This also follows by induction on $s$: the new branch is the cover
of a general curve section with $s-1$ previous roots, and its
final section is the zero-dimensional complete intersection.

At $s=N$, write $x_d=1-1/d$. We obtain the exact identity
\begin{equation}\label{eq:mu-cover}
 \frac{\mu(X_d)}{d^N}
 =\mu+1+Nx_d(\mu_1-1)+\binom N2x_d^2e-d^{-N}.
\end{equation}
In particular,
\begin{equation}\label{eq:M}
 \lim_{d\to\infty}\frac{\mu(X_d)}{d^N}
 =M:=\mu+1+N(\mu_1-1)+\binom N2e.
\end{equation}

\subsection{Canonical characters}

\begin{proposition}\label{prop:genus-cover}
The geometric genus of $X_d$ is
\begin{equation}\label{eq:pg-cover-finite}
 \pg(X_d)=
 \sum_{0\leq j_1,\ldots,j_N<d}
 H_X\left(\frac{j_1+\cdots+j_N}{d}\right).
\end{equation}
Write $\E$ for expectation. If $U_1,\ldots,U_N$ are independent
uniform random variables on $[0,1]$ and $T=U_1+\cdots+U_N$, then
\begin{equation}\label{eq:pg-cover-limit}
 \lim_{d\to\infty}\frac{\pg(X_d)}{d^N}=\E H_X(T).
\end{equation}
\end{proposition}

\begin{proof}
Choose a generator $\eta$ of the Gorenstein module $\omega_X$.
Finite complete intersection duality, or the residue formula for the
monic root equations, gives a generator of $\omega_{X_d}$ on the
unramified locus proportional to
\[
 \frac{p_d^*\eta}{u_1^{d-1}\cdots u_N^{d-1}}.
\]
Multiplication by the finite-free monomial basis gives the character
decomposition of $p_{d*}\omega_{X_d}$, with terms
\begin{equation}\label{eq:canonical-character}
 h\,p_d^*\eta\prod_{i=1}^N u_i^{a_i-d+1},
 \qquad h\in\OO_X,\quad 0\leq a_i<d.
\end{equation}
The scalar factor $d^{-N}$ is a unit.

A canonical form on the smooth part of a normal surface extends
holomorphically to a resolution if and only if its squared norm is
locally integrable. This can be checked in coordinates on the
resolution: an integer pole of order at least one is not square
integrable, and a form with no divisorial pole extends on the smooth
resolution. Integration on the finite unramified locus in
\eqref{eq:canonical-character} is, up to a positive constant, integration
of $h\eta$ on $X$ with weight
\begin{equation}\label{eq:character-weight}
 \prod_{i=1}^N |l_i|^{-2\alpha_i},\qquad
 \alpha_i=\frac{d-1-a_i}{d}\in[0,1).
\end{equation}
The branch sets have measure zero, so the integrability test is
unchanged by deleting them for the change of variables.

On the chosen resolution, $\operatorname{div}(l_i)=D+C_i'$.
At a strict branch component its coefficient in
\eqref{eq:character-weight} is $\alpha_i<1$. The pullback of
$h\eta$ is holomorphic there, since $\pi$ is an isomorphism off
the exceptional fibre. Such a component imposes no further
integer vanishing condition. Along an exceptional component $E$,
the weight is
$(\alpha_1+\cdots+\alpha_N)\operatorname{ord}_E(D)$.
The simple normal crossing condition makes the tests in the local
coordinates separate. The same calculation as in
\eqref{eq:weighted-L2} therefore says that the character form extends
exactly when
\[
 h\eta\in\JJ_X(\alpha_1+\cdots+\alpha_N).
\]
In particular the floor, including its value at an integer, is the
one in \eqref{eq:JH}.

The extending forms form a $G_d$-stable submodule. Character
projection preserves extension, so the quotient of canonical
modules is the direct sum of the quotients just computed.
By Lemma~\ref{lem:canonical-genus} applied to the normal
Gorenstein surface $X_d$, its total length is $\pg(X_d)$.
Reindex $j_i=d-1-a_i$ to obtain \eqref{eq:pg-cover-finite}.
The function $H_X$ has finitely many jumps on $[0,N]$, so this
sum divided by $d^N$ is a convergent Riemann sum on $[0,1]^N$.
This proves \eqref{eq:pg-cover-limit}.
\end{proof}

\subsection{The first Betti number of the link}
Let $L$ denote the link of $X$, and let $B\subset L$ be the union
of the links of the reduced curves $l_i=0$. Let $K$ be the exterior
obtained by deleting open tubular neighbourhoods of these link
components. The root cover induces an unramified $G_d$-cover
$K_d\to K$. Completing it over the branch components fills its
boundary tori with solid tori and gives a link $L_d$ of $X_d$.
For precision, choose a representative on which every sufficiently
small positive level of the squared Euclidean radius is transverse
to $X\setminus\{0\}$ and to each punctured branch curve.
Off the branch locus, $p_d$ is a local biholomorphism.
At a branch point its local model is $(u,v)\mapsto(u^d,v)$;
the image of its differential contains the branch tangent line,
on which the differential of the radius is nonzero.
Thus every such base level pulls back to a regular level for every $d$.
The pulled-back radius is a real analytic rug function on $X_d$,
meaning a nonnegative real analytic function with isolated zero
at the origin. Its sufficiently small levels are links of $X_d$,
and the absence of critical levels identifies them with the preimage
of the fixed base level. Rug-function invariance identifies these
with the ordinary spherical link \cite[Chapter 2, \S A]{Looijenga}.
Deleting fixed tubular neighbourhoods downstairs therefore gives
the same exterior $K$ for every $d$.

\begin{lemma}\label{lem:link-growth}
For the fixed source and the fixed general coordinate tuple,
\begin{equation}\label{eq:link-growth}
 b_1(L_d)=O(d^{N-1}).
\end{equation}
\end{lemma}

\begin{proof}
The maps $l_i/|l_i|$ define a homomorphism
\[
 \varphi:\pi_1(K)\longrightarrow\Z^N.
\]
A small meridian about a component belonging to $l_i=0$ maps
to the $i$th standard basis vector, because the curve is reduced
and the other $l_j$ are nonzero there. In particular, the
homomorphism is surjective, and reduction modulo $d$ describes
$K_d\to K$.

The compact manifold $K$ has a finite CW structure. Its cellular
complex with rank-one coefficients induced by $\varphi$ has matrices
over $\C[z_1^{\pm1},\ldots,z_N^{\pm1}]$. The local system $\C_z$
has monodromy $\prod_i z_i^{\varphi_i(\gamma)}$ along a loop $\gamma$.
Hence
\[
 \Sigma=\{z\in(\C^*)^N:H^1(K;\C_z)\ne0\}
\]
is a Zariski closed algebraic subset, defined by rank conditions
on two consecutive matrices. Also $\dim H^1(K;\C_z)$ is bounded
by the fixed number of one-cells.

We verify that $\Sigma$ is proper. The reduced function
$g=l_1\cdots l_N$ on $X$ defines a Milnor open book on its link
exterior. At a point of $l_i=0$ away from the origin, the other
$l_j$ are nonzero and $dg=(\prod_{j\ne i}l_j)\,dl_i$ is nonzero
on the tangent space of $X$. If critical points of $g$ on the smooth
locus accumulated at the origin, complex analytic curve selection
in the rank-deficiency locus of $d(F,g)$ would give a nonconstant
analytic arc $\gamma$ of critical points tending to the origin.
Then $(g\circ\gamma)'=0$, so $g\circ\gamma=0$, contradicting
the preceding nonvanishing. Thus the Milnor fibration theorem for a function on
an ICIS applies; its fibre has finite CW type
\cite{Looijenga}. The coefficient system with
$z_1=\cdots=z_N=\lambda$ is the pullback of the scalar system
on the base circle of this fibration. Its Wang sequence shows
that $H^1$ vanishes when $\lambda$ avoids the finitely many
eigenvalues, or their inverses according to convention, of
monodromy on $H^0$ and $H^1$ of the fibre. Therefore a generic
point of this diagonal does not lie in $\Sigma$.

Choose a nonzero Laurent polynomial vanishing on $\Sigma$ and
multiply it by a monomial to obtain a nonzero polynomial $Q$.
If $S_d$ is the set of $d$th roots of unity, elementary polynomial
root counting gives
\begin{equation}\label{eq:grid-count}
 \#\{z\in S_d^N:Q(z)=0\}\leq(\deg Q)d^{N-1}.
\end{equation}
For completeness, this follows by induction on the number of
variables: outside the zero set of the leading nonzero coefficient
in the last variable, there are at most its degree many roots;
the exceptional choices are bounded by the induction hypothesis.
The bound also holds when the right side exceeds the grid size.

Finite abelian character decomposition over $\C$ gives
\[
 b_1(K_d)=\sum_{z\in S_d^N}\dim H^1(K;\C_z).
\]
Only the points of $\Sigma$ contribute. The uniform bound on
each summand and \eqref{eq:grid-count} prove
$b_1(K_d)=O(d^{N-1})$. Finally, filling a torus by a solid torus
cannot increase the first Betti number: the solid torus's first
homology is generated by the image of its boundary, as the
Mayer--Vietoris sequence shows. Applying this to all boundary
tori gives $b_1(L_d)\leq b_1(K_d)$ and proves the lemma.
\end{proof}

\begin{remark}\label{rem:exceptional}
For any normal surface singularity, the first Betti number of its
link equals that of the reduced exceptional curve on a good
resolution. Let $W$ be a regular neighbourhood of the exceptional
divisor. It retracts onto that divisor, so Poincar\'e--Lefschetz
duality gives
\[
 H_1(W,\partial W;\mathbb Q)\simeq H^3(W;\mathbb Q)=0.
\]
The map $H_2(W;\mathbb Q)\to H_2(W,\partial W;\mathbb Q)$
is given by the nonsingular negative definite intersection matrix
and is an isomorphism. The relative homology sequence therefore
identifies $H_1(\partial W;\mathbb Q)$ with $H_1(W;\mathbb Q)$,
which is the first rational homology of the divisor.
Blowups leave this first Betti number
unchanged. If $s$ is the number of exceptional components on the
minimal resolution, then its connected reduced exceptional set
has
\[
 \chi_{\mathrm{top}}(E_{\min})=1-b_1(L)+s.
\]
Consequently Enokizono's theorem implies
\begin{equation}\label{eq:enokizono-link}
 \frac{12(N-1)}{3N-5}\pg(X)
 \leq\mu(X)+b_1(L)-s\leq\mu(X)+b_1(L).
\end{equation}
Lemma~\ref{lem:link-growth} controls the Betti term in this inequality.
\end{remark}

\section{Averaging the canonical filtration}\label{sec:moments}

Apply \eqref{eq:enokizono-link} to $X_d$. By
Lemma~\ref{lem:cover-geometry}, its embedding dimension is the
fixed number $N$. Divide by $d^N$ and use
\eqref{eq:M}, Proposition~\ref{prop:genus-cover}, and
Lemma~\ref{lem:link-growth}. The result is
\begin{equation}\label{eq:limit-enokizono}
 \frac{12(N-1)}{3N-5}\E H_X(T)\leq M,
 \qquad T=U_1+\cdots+U_N.
\end{equation}
We now evaluate the left side using only the one-dimensional
sectional data.

\begin{lemma}\label{lem:phase-moments}
Let $N\geq3$, let $T$ be the sum of $N$ independent uniform
variables on $[0,1]$, and let $v=\fr{T}$. For every bounded
integrable function $\phi$ on $[0,1]$ and $j=0,1,2$,
\begin{equation}\label{eq:phase-moments}
 \E[T^j\phi(v)]=\E[T^j]\int_0^1\phi(v)\dd v.
\end{equation}
Moreover,
\[
 \E T=\frac N2,\qquad
 \E T^2=\frac{N^2}{4}+\frac N{12}.
\]
\end{lemma}

\begin{proof}
The characteristic function is
\[
 \E \exp\!\left(i\xi T\right)=\left(\frac{\exp\!\left(i\xi\right)-1}{i\xi}\right)^N.
\]
At $\xi=2\pi k$ for every nonzero integer $k$, it has a zero
of order $N$. Differentiating at most twice gives
$\E[T^j \exp\!\left(2\pi i kT\right)]=0$ for $j=0,1,2$.
For each $j$, the finite measure on the circle obtained by
weighting the distribution of $v$ by $T^j$ therefore has all
nonconstant Fourier coefficients equal to zero. Uniqueness of
Fourier coefficients for finite measures identifies it with
$\E[T^j]$ times Lebesgue measure, proving
\eqref{eq:phase-moments}. The two moments follow by adding the
means $1/2$ and variances $1/12$ of the independent summands.
\end{proof}

\begin{proposition}\label{prop:average}
With $V,e,J,\mu_1$ as above,
\begin{equation}\label{eq:V-cover}
 \E H_X(T)=V+\frac{N-1}{4}(\mu_1-1)
 +\frac{(N-1)(3N-2)}{24}e+\frac J{12}.
\end{equation}
\end{proposition}

\begin{proof}
Write $k=T-v$. The unit-cell formula \eqref{eq:unit-cell}
and Lemma~\ref{lem:phase-moments} give
\begin{align}\label{eq:average-first}
 \E H_X(T)
 &=V+\int_0^1\left(\frac N2-v\right)H_C(v)\dd v
   +\frac e2\E[(T-v)(T-v-1)].
\end{align}
The same moment identities yield
\begin{align*}
 \E[(T-v)(T-v-1)]
 &=\E T^2-2\E(Tv)-\E T+\E(v^2)+\E v\\
 &=\frac{N^2}{4}-\frac{11N}{12}+\frac56
 =\frac{(3N-5)(N-2)}{12}.
\end{align*}
For every positive integer $b$, direct integration over the
$b$ intervals of length $1/b$ gives
\begin{equation}\label{eq:floor-integrals}
 \int_0^1\fl{bv}\dd v=\frac{b-1}{2},\qquad
 \int_0^1v\fl{bv}\dd v=\frac b3-\frac14-\frac1{12b}.
\end{equation}
Use \eqref{eq:curve-H} to compute
\begin{align*}
 \int_0^1\left(\frac N2-v\right)H_C(v)\dd v
 &=\frac{N-1}{2}\delta_C
 +\frac{3N-4}{12}e-\frac{N-1}{4}\rho+\frac J{12}\\
 &=\frac{N-1}{4}(\mu_1-1)
 +\frac{3N-4}{12}e+\frac J{12}.
\end{align*}
The second line uses $2\delta_C=\mu_1+\rho-1$.
Substitution into \eqref{eq:average-first} gives
\eqref{eq:V-cover}, since
\[
 2(3N-4)+(3N-5)(N-2)=(N-1)(3N-2).
\]
\end{proof}

\begin{proposition}\label{prop:cover-bound}
Every singular isolated complete intersection surface of minimal
embedding codimension $r$ satisfies
\begin{equation}\label{eq:cover-bound}
 (3r+1)\mu
 \geq12(r+1)V-(r-1)\mu_1+(r+1)(e+J-2).
\end{equation}
\end{proposition}

\begin{proof}
Insert \eqref{eq:M} and \eqref{eq:V-cover} into
\eqref{eq:limit-enokizono}. After multiplication by $3N-5$
and collection of terms, the inequality is
\[
 (3N-5)\mu\geq12(N-1)V-(N-3)(\mu_1-1)
 +(N-1)(e+J)-(3N-5).
\]
Its constant terms combine to $-2(N-1)$. Since $N=r+2$,
this is \eqref{eq:cover-bound}.
\end{proof}

\begin{corollary}\label{cor:hypersurface}
For a singular isolated hypersurface surface,
\begin{equation}\label{eq:hypersurface-correction}
 \mu\geq6V+\frac{e+J}{2}-1>6\pg.
\end{equation}
\end{corollary}

\begin{proof}
Set $r=1$ in \eqref{eq:cover-bound}. The sectional Milnor term
vanishes. Since $e\geq2$, $J>0$, and $V\geq\pg$, the
correction $(e+J)/2-1$ is strictly positive.
\end{proof}

\section{A sectional Jacobian inequality}\label{sec:polar}

Let $A=\OO_{X,0}$ and let
$F_1,\ldots,F_r\in\C\{x_1,\ldots,x_{r+2}\}$ be a minimal
defining regular sequence. Each $F_i$ has order at least two.
Write
\[
 \mathsf A=\left(\frac{\partial F_i}{\partial x_j}\right):
 \OO_X^{r+2}\longrightarrow\OO_X^r.
\]
The matrix has rank $r$ off the origin. Put
\begin{equation}\label{eq:L12}
 L_2=\mu+\mu_1,\qquad L_1=\mu_1+e-1.
\end{equation}

\begin{theorem}\label{thm:polar}
With this notation,
\begin{equation}\label{eq:polar}
 2L_2\geq\frac{r+1}{r}\frac{L_1^2}{e}
 \geq(r+1)L_1.
\end{equation}
\end{theorem}

We prove the theorem on one resolution. In addition to principalizing
$\mm_X$, principalize the ideal of maximal minors of $\mathsf A$.
The zero sets of both ideals are $\{0\}$. Further modifications
will also be isomorphisms outside the exceptional fibre.

\subsection{The image bundle and a target flag}

\begin{lemma}\label{lem:image-bundle}
On this resolution the actual image of the pulled-back Jacobian is
a locally free sheaf $\EE$ of rank $r$, generated by its original
$r+2$ columns. It injects into $\FF=\OO_Y^r$, equals $\FF$ off
the exceptional fibre, and satisfies
\[
 \EE\subseteq\FF(-D),\qquad
 \det\EE=\OO_Y(-Z)
\]
for an effective exceptional divisor $Z$.
\end{lemma}

\begin{proof}
On a chart where the ideal generated by the pulled-back maximal minors is principal,
some original minor generates it near each point: the quotients of
the original minors by a local generator generate the unit ideal.
Choose the corresponding $r$ columns. Cramer's rule expresses
each remaining column as their linear combination, whose coefficients
are ratios of original maximal minors to the chosen one. These
ratios are regular on the chart. The chosen columns are linearly
independent over the meromorphic function field, so their image is
free. These images glue to the actual image sheaf $\EE$.

The determinant of its inclusion in $\FF$ defines $Z$.
Every Jacobian entry lies in $\mm_X$ by minimality of the
embedding, giving $\EE\subseteq\FF(-D)$. A subsequent pullback
preserves these properties: the pulled-back map of locally free
sheaves is generically injective, and its kernel, being torsion in
a locally free sheaf, is zero. Its image is generated by the same
pulled-back columns.
\end{proof}

\begin{lemma}\label{lem:flag}
After further principalizations there are effective exceptional
divisors $Z_1,\ldots,Z_r$ such that
\begin{equation}\label{eq:flag-divisors}
 Z=Z_1+\cdots+Z_r,\qquad Z_i\geq D,
\end{equation}
and
\begin{equation}\label{eq:flag-K}
 [\EE^*/\FF^*]=\sum_{i=1}^r[\OO_{Z_i}(Z_i)]
\end{equation}
in the Grothendieck group of coherent sheaves supported on the
exceptional fibre.
\end{lemma}

\begin{proof}
Fix a constant flag in the trivial target $\FF$. Project $\EE$
to the last target line. Its image is an ideal sheaf equal to
$\OO_Y$ off the exceptional fibre. Principalize this image and
resolve so that it is the invertible ideal $\OO_Y(-Z_r)$.
Its kernel $\EE'$ is locally free and lies in the remaining
trivial target $\FF'$. Thus
\[
 0\longrightarrow\EE'\longrightarrow\EE
 \longrightarrow\OO_Y(-Z_r)\longrightarrow0
\]
is locally split. Repeat with the next constant target line.
Every previously constructed sequence stays exact under later
pullbacks because its quotient is locally free. All residual
base ideals are principalized before the next step, so there is
no residual zero-dimensional quotient at the end of this procedure.

At each step the kernel is contained in the corresponding
$\FF'(-D)$. Its projection image is therefore contained in
$\OO_Y(-D)$, which gives $Z_i\geq D$.
Taking determinants of the successive locally split sequences
gives $Z=\sum_i Z_i$.

For one step, dualize the displayed sequence and compare it
with the dual sequence of the constant target flag. The vertical
maps are injections, and the snake lemma gives
\[
 0\longrightarrow\OO_Y(Z_r)/\OO_Y
 \longrightarrow\EE^*/\FF^*
 \longrightarrow(\EE')^*/(\FF')^*\longrightarrow0.
\]
The first quotient is $\OO_{Z_r}(Z_r)$. Induction proves
\eqref{eq:flag-K}.
\end{proof}

Resolve the union of the exceptional divisors once more if necessary.
All previous locally split sequences and divisor equalities remain
valid. We use this common resolution for the following argument.

\subsection{A general directional Jacobian}

\begin{lemma}\label{lem:general-W}
For a general linear form $l$ on $\C^{r+2}$, the subspace
$W=\ker l$, of dimension $r+1$, generates $\EE$ in a
neighbourhood of the exceptional fibre.
\end{lemma}

\begin{proof}
At each point $y$ of the exceptional fibre, write $\EE_y$ for
the vector-bundle fibre $\EE\otimes\C(y)$. Evaluation is a
surjection $\C^{r+2}\to\EE_y$ with a two-dimensional kernel
$K_y$. The restriction to $W$ fails to be onto exactly when
$K_y\subset W$. This is a codimension-two condition in the
projective space of hyperplanes in $\C^{r+2}$.
The incidence variety of bad pairs $(y,W)$ has dimension at most
$1+(r+1-2)=r$, while the parameter space of $W$ has dimension
$r+1$. Its projection is closed by properness of the exceptional
fibre. A general $W$ therefore avoids all bad pairs.
The coherent cokernel of $W\otimes\OO_Y\to\EE$ vanishes on
the fibre; after shrinking the representative it vanishes near
the fibre as well.
\end{proof}

Choose $l$ also generally for the curve section and for Bertini
on this resolution, and put $C=X\cap(l=0)$.
All resolutions and target-flag principalizations above can be
fixed before choosing the linear forms. We impose these finite
general-position requirements together with those in
Section~\ref{sec:cover}, and take $l=l_1$ there. Thus the curve
in the intersection calculation is the same curve used to
define $\mu_1$, the $b_j$, and $J$ in the covering calculation.
Let $\mathsf A_W$ be the $r\times(r+1)$ matrix of the Jacobian
in a constant basis of $W$. Expansion along the last row $dl$
in \eqref{eq:LG} gives
\begin{equation}\label{eq:HB-length}
 \len A/I_r(\mathsf A_W)=L_2.
\end{equation}
In particular, the maximal-minor ideal is primary to the maximal
ideal of $A$ and has grade two in this Cohen--Macaulay ring.

\subsection{Hilbert--Burch and the intersection calculation}
The Hilbert--Burch theorem gives a perfect free resolution
\begin{equation}\label{eq:HB-downstairs}
 0\longrightarrow A^r\xrightarrow{\mathsf A_W^{\mathsf t}}
 A^{r+1}\xrightarrow{\text{signed minors}}A
 \longrightarrow A/I_r(\mathsf A_W)\longrightarrow0.
\end{equation}
The grade-two Hilbert--Burch theorem applies over the
Cohen--Macaulay ring $A$ \cite[Theorem 20.15(b)]{Eisenbud}.

\begin{lemma}\label{lem:HB-intersection}
On the resolution above,
\begin{equation}\label{eq:HB-intersection}
 2L_2=-Z^2-\sum_{i=1}^rZ_i^2.
\end{equation}
\end{lemma}

\begin{proof}
Pull back the free complex in \eqref{eq:HB-downstairs}, putting
the three terms in homological degrees $2,1,0$. By
Lemma~\ref{lem:general-W}, there is an exact sequence
\[
 0\longrightarrow\OO_Y(Z)\longrightarrow\OO_Y^{r+1}
 \longrightarrow\EE\longrightarrow0.
\]
The first line bundle is $\det(\EE)^{-1}$ by determinants.
Dualizing gives
\[
 0\longrightarrow\EE^*\longrightarrow\OO_Y^{r+1}
 \longrightarrow\OO_Y(-Z)\longrightarrow0.
\]
Composing the last map with $\OO_Y(-Z)\hookrightarrow\OO_Y$
gives the signed-minor map of the pulled-back complex, up to
the fixed choice of orientation of the free source. Its first
map is the inclusion of $\FF^*$ in $\EE^*$ followed by
$\EE^*\hookrightarrow\OO_Y^{r+1}$. Thus its only nonzero
homology sheaves are
\begin{equation}\label{eq:HB-homology}
 \mathcal H_0=\OO_Z,\qquad
 \mathcal H_1=\EE^*/\FF^*,\qquad \mathcal H_2=0.
\end{equation}

For a coherent sheaf $\mathcal G$ with proper exceptional support,
write
\[
 \chi(\mathcal G)=\sum_i(-1)^i\dim_{\C}H^i(Y,\mathcal G).
\]
We compute the Euler difference of these homology sheaves.
Let $\mathcal K$ be the downstairs perfect complex. Derived
projection gives
\[
 R\pi_*(L\pi^*\mathcal K)
 \simeq \mathcal K\mathbin{\otimes}^{L}R\pi_*\OO_Y.
\]
The sheaf $\pi_*\OO_Y$ is $\OO_X$ by normality. The higher
direct images are of finite length at the origin. For any
finite-length module $Q$, the Euler characteristic of
$\mathcal K\otimes Q$ is
\[
 \bigl(1-(r+1)+r\bigr)\len Q=0.
\]
Therefore these higher direct images make no contribution to
the Euler characteristic of the displayed derived tensor
product. By \eqref{eq:HB-length} and \eqref{eq:HB-homology},
\begin{equation}\label{eq:HB-Euler}
 L_2=\chi(\OO_Z)-\chi(\EE^*/\FF^*).
\end{equation}
All sheaves on the right have proper support.

For an effective exceptional cycle $B$ on a smooth surface,
Riemann--Roch on its components gives
\begin{equation}\label{eq:cycle-RR}
 \chi(\OO_B)=-\frac{B^2+K_YB}{2},\qquad
 \chi(\OO_B(B))=\frac{B^2-K_YB}{2}.
\end{equation}
These formulas also hold for nonreduced cycles. To check the
first one directly, remove a smooth component $E$ once and
use
\[
 0\longrightarrow\OO_E(-(B-E))\longrightarrow\OO_B
 \longrightarrow\OO_{B-E}\longrightarrow0.
\]
Riemann--Roch on $E$, together with
$2g(E)-2=(K_Y+E)E$, proves the formula by induction on the
total multiplicity of $B$. Applying the same induction with
a line bundle twist shows
$\chi(\OO_B(A))=\chi(\OO_B)+AB$ for any divisor $A$,
which gives the second formula at $A=B$.

Finally insert \eqref{eq:flag-K} into \eqref{eq:HB-Euler}
and use \eqref{eq:cycle-RR}. Since $Z=\sum_iZ_i$, all
terms involving $K_Y$ cancel. The remaining equality is
\eqref{eq:HB-intersection}.
\end{proof}

\subsection{The curve section and Cauchy--Schwarz}

\begin{lemma}\label{lem:curve-intersection}
For jointly general $l,l'$,
\begin{equation}\label{eq:curve-intersection}
 L_1=-ZD,\qquad e=-D^2.
\end{equation}
\end{lemma}

\begin{proof}
Fix $l$ as above. Its strict transform $C'$ is smooth near
the exceptional fibre and meets it in finitely many transverse
points, one for each normalization branch counted at its
point over the origin. The space $W=\ker l$ generates $\EE$
at these points. After conditioning on $l$, choose $l'$ so
that the $r$-plane
$W'=\ker l\cap\ker l'$ maps isomorphically to $\EE_y$
at all these finitely many points. Such a choice is possible
because failure at each point is a proper closed condition
on the hyperplanes of $W$.
Write $\mathsf A_{W'}$ for the $r\times r$ Jacobian matrix in
a constant basis of $W'$.

On each branch of $C$, the determinant of the $r$ directional
columns from $W'$ therefore has precisely the vanishing order
of $Z$; the determinant of their map to $\EE$ is a unit
at the point over the origin. Apply \eqref{eq:LG} to the
complete intersection curve $C$ in the hyperplane $l=0$
and its function $l'$. The zero-dimensional section has
length $e$ and Milnor number $e-1$. Expansion of the
Jacobian determinant along $dl'$ gives
\[
 L_1=\len\OO_C/(\det\mathsf A_{W'}).
\]
For a nonzerodivisor on a reduced Cohen--Macaulay curve,
its colength equals the sum of its orders on the
normalization branches. This follows by comparing
$\OO_C\subset\nu_*\OO_{C'}$: multiplication on the
finite-length cokernel has equal kernel and cokernel
lengths, so it contributes zero to the length difference.
Consequently $L_1=ZC'$.
Since $\operatorname{div}(l\circ\pi)=C'+D$ is principal
and $Z$ is compact, $ZC'=-ZD$.

Similarly, a second general linear form has, on the
normalization of $C$, the branch orders $b_j$. Its colength
is $e=\sum b_j=DC'$. As $D(C'+D)=0$, we get
$e=-D^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:polar}]
The exceptional intersection matrix of a resolution of a normal
complex surface singularity is negative definite
\cite{GrauertExceptional,Mumford}. Thus
\[
 (A,B)=-A\cdot B
\]
is a positive definite inner product on the real vector
space of exceptional cycles. By \eqref{eq:flag-divisors},
\eqref{eq:HB-intersection}, and Cauchy--Schwarz,
\begin{align}\label{eq:two-Cauchy}
 2L_2
 &=(Z,Z)+\sum_i(Z_i,Z_i)\notag\\
 &\geq\left(1+\frac1r\right)(Z,Z)
 \geq\frac{r+1}{r}\frac{(Z,D)^2}{(D,D)}
 =\frac{r+1}{r}\frac{L_1^2}{e}.
\end{align}
The first inequality is
$\sum_i\|Z_i\|^2\geq\|\sum_iZ_i\|^2/r$.
For the linear comparison, $Z-rD$ is effective by
\eqref{eq:flag-divisors}. Since $-D$ is relatively nef,
\[
 L_1=-ZD\geq-rD^2=re.
\]
Substitution in the preceding quadratic bound proves the
second inequality in \eqref{eq:polar}.
\end{proof}

\section{The surface inequalities}\label{sec:conclusion}

The surface estimates follow from Proposition~\ref{prop:cover-bound}
and Theorem~\ref{thm:polar}. We give the numerical steps,
including the small multiplicity cases responsible for
strictness.

\begin{proposition}\label{prop:four-correction}
Let
\[
 \mathcal P=2(\mu+\mu_1)-(r+1)(\mu_1+e-1)\geq0.
\]
Then
\begin{equation}\label{eq:four-correction}
 \mu\geq4V+\frac{2e+J-3}{3}+\frac{\mathcal P}{3(r+1)}.
\end{equation}
In particular, $\mu>4\pg$.
\end{proposition}

\begin{proof}
The definition of $\mathcal P$ gives
\[
 -(r-1)\mu_1=\mathcal P-2\mu+(r+1)(e-1).
\]
Insert this equality into \eqref{eq:cover-bound}, collect
$3(r+1)\mu$ on the left, and divide by $3(r+1)$.
This proves \eqref{eq:four-correction}. A singular surface
has $e\geq2$, and $J>0$, so $2e+J-3>0$.
Use $V\geq\pg$ to obtain the strict inequality.
\end{proof}

\begin{lemma}\label{lem:multiplicity}
A minimally embedded ICIS surface of codimension $r$ has
$e\geq r+1$. In codimension two it has $e\geq4$.
\end{lemma}

\begin{proof}
Quotient by two general independent linear forms. Since
$X$ is Cohen--Macaulay, the resulting Artinian ring has
length $e$. Its embedding dimension is $r$: in a minimal
presentation it is a quotient of $\C\{z_1,\ldots,z_r\}$
by $r$ equations of order at least two. Its degree-zero
and degree-one associated graded pieces therefore have
dimensions $1$ and $r$, giving $e\geq r+1$.

When $r=2$, the space of quadratic monomials has
dimension three. The quadratic parts of the two equations
span a space of dimension at most two, so the degree-two
piece of the quotient has dimension at least one. Hence
its first three Hilbert function values are at least
$1,2,1$, and $e\geq4$.
\end{proof}

\begin{proof}[Proof of Theorem A]
Set
\begin{equation}\label{eq:xP}
 x=\frac{L_1}{e}\geq r,\qquad
 P_r(x)=\frac{r+1}{2r}x^2-x+1.
\end{equation}
Since $\mu_1=e(x-1)+1$, the quadratic inequality in
Theorem~\ref{thm:polar} is equivalent to
\begin{equation}\label{eq:mu-P}
 \mu+1\geq eP_r(x).
\end{equation}
Rewriting \eqref{eq:cover-bound} in these variables gives
\begin{equation}\label{eq:cover-x}
 (3r+1)(\mu+1)
 \geq12(r+1)V+e\bigl(-(r-1)x+2r\bigr)+(r+1)J.
\end{equation}
Put $\theta=2(r-1)/(r+1)\geq0$ and add $\theta$ times
\eqref{eq:mu-P} to \eqref{eq:cover-x}. Then
\begin{equation}\label{eq:theta-combination}
 (3r+1+\theta)(\mu+1)
 \geq12(r+1)V+e f_r(x)+(r+1)J,
\end{equation}
where
\[
 f_r(x)=\theta P_r(x)-(r-1)x+2r.
\]
Direct differentiation gives
\[
 f_r(r)=\frac{2(3r-1)}{r+1},\qquad
 f_r'(r)=\frac{(r-1)^2}{r+1},\qquad f_r''(x)\geq0.
\]
Thus $f_r(x)\geq2(3r-1)/(r+1)$ for $x\geq r$.

When $r=1$, one has $\theta=0$, $f_r=2$, and
$e f_r\geq4=3r+1+\theta$ because $e\geq2$.
When $r\geq2$, Lemma~\ref{lem:multiplicity} gives
\[
 e f_r(x)\geq2(3r-1)\geq3r+1+\theta,
\]
the second difference being
$(r-1)(3r+1)/(r+1)\geq0$.
Since $(r+1)J>0$, \eqref{eq:theta-combination} now implies
\[
 (3r+1+\theta)\mu>12(r+1)V.
\]
Finally,
\[
 \frac{12(r+1)}{3r+1+2(r-1)/(r+1)}
 =4+\frac{16}{3(r+1)^2-4}.
\]
Together with $V\geq\pg$, this is
\eqref{eq:main-beta}. It also proves the stronger inequality
with $V$ in place of $\pg$.
\end{proof}

\begin{proof}[Proof of Theorem B]
Take $r=2$ in \eqref{eq:mu-P} and \eqref{eq:cover-x},
and use $\theta=1/5$ instead of $2/3$. The relevant expression
is
\[
 \frac15P_2(x)-x+4
 =\frac3{20}(x-4)^2+\frac95\geq\frac95.
\]
By Lemma~\ref{lem:multiplicity}, $e\geq4$, so
$e(9/5)\geq36/5=7+1/5$. The same addition as in
\eqref{eq:theta-combination}, now with the strictly positive
term $3J$, yields
\[
 \frac{36}{5}\mu>36V.
\]
Hence $\mu>5V\geq5\pg$, as asserted.
\end{proof}

\subsection{Ordinary cones}
Suppose that $X$ is the cone over a
smooth projective complete intersection curve of multidegree
$(d_1,\ldots,d_r)$, where $d_i\geq2$. Blowing up the vertex
resolves $X$; its exceptional divisor has coefficient one in
$D$. Therefore $H_X(v)=\pg$ for $0\leq v<1$ and
$V=\pg$. A general section consists of $e=\prod_i d_i$
smooth branches of order one, so $J=e$.

For an ordinary hypersurface cone of degree $d$,
\[
 \mu=(d-1)^3,\qquad \pg=\binom d3,\qquad e=J=d.
\]
It follows that $\mu-6\pg=d-1$, which is equality in
\eqref{eq:hypersurface-correction}. For an intersection
of $r$ general quadrics,
\[
 e=2^r,\qquad
 \mu=e\frac{r^2-r+2}{2}-1,\qquad
 \pg=\frac{e\,r(r-1)}8,\qquad \mu_1=(r-1)e+1.
\]
The graded coordinate ring has Hilbert series $(1+t)^r/(1-t)^2$.
The Koszul resolution of $r$ quadratic equations in $r+2$ variables
gives its canonical shift $2r-(r+2)=r-2$.
Morales' formula \cite[Theorem 4.1]{M87} and
Lemma~\ref{lem:duality} therefore give
\[
 \pg=\sum_{k=0}^{r-2}[t^k]\frac{(1+t)^r}{(1-t)^2}
 =[t^{r-2}]\frac{(1+t)^r}{(1-t)^3}.
\]
Expanding the numerator yields
\[
 \pg
 =\sum_{j=0}^{r-2}\binom rj\binom{r-j}{2}
 =\binom r2\,2^{r-2}.
\]
The sum is zero for $r=1$. The last identity counts a chosen
pair inside a subset of an $r$-element set: choose the pair
first, then any subset of its $r-2$ remaining elements.
The homogeneous Milnor formula
\cite[Proposition 2.1]{KNcorrected} gives
\[
 \begin{aligned}
 \mu+1
 &=2^r[z^2]\frac{(1-z)^{r+2}}{(1-2z)^r}\\
 &=2^r\left(2r(r+1)-2r(r+2)+\binom{r+2}{2}\right)
 =2^r\frac{r^2-r+2}{2}.
 \end{aligned}
\]
The corresponding curve formula is
\[
 \mu_1-1=2^r[z]\frac{(1-z)^{r+1}}{(1-2z)^r}=2^r(r-1).
\]
These values give
$\mu=4\pg+e-1$, so equality is attained in
\eqref{eq:four-correction}, with $\mathcal P=0$. For $r\geq2$,
\[
 \frac{\mu}{\pg}
 =4+\frac{8(1-2^{-r})}{r(r-1)}\longrightarrow4.
\]
Thus $4$ is the optimal constant independent of $r$.

\section{Weighted complete intersections of codimension two}\label{sec:formulas}

A positive-weight quasihomogeneous germ has a defining regular
sequence homogeneous for one positive grading. Positive weights make
each homogeneous defining series a polynomial. The weights can be
chosen rational: the finitely many equal-weight conditions form a
linear system with integer coefficients, whose rational solutions
are dense in its real solution space. Positivity is open in that
space. An equation with a nonzero linear part can be taken as a
homogeneous coordinate and eliminated. A nonlinear monomial of the
same positive weight involves only variables of smaller weight, so
this coordinate change has a polynomial inverse. Repeating this
process gives a minimal homogeneous presentation.

In Sections~\ref{sec:formulas}--\ref{sec:surfaceconstant},
take $r=2$, so $N=n+2$, with $n\geq2$. Give the polynomial ring $\C[x_1,\ldots,x_N]$ positive integer weights $w_1,\ldots,w_N$: the weighted degree of $x_1^{i_1}\cdots x_N^{i_N}$ is $\sum_j w_ji_j$. We write $\wt(x_i)=w_i$ for the weight of a coordinate.
Positive rational weights can be multiplied, together with all equation degrees, by a common positive integer to obtain this grading. Let $f,g$ be weighted homogeneous polynomials of weighted degrees $d_1,d_2$, respectively, ordered so that $d_1\le d_2$. Assume they form a regular sequence. Thus $f$ is a nonzerodivisor and the class of $g$ is a nonzerodivisor modulo $(f)$. Set
\[
 R=\C[x_1,\ldots,x_N]/(f,g),\qquad X=\Spec R.
\]
Assume that $(X,0)$ is singular at the origin and smooth on a punctured neighbourhood of the origin. Write $\mathfrak m=(x_1,\ldots,x_N)$ and assume $f,g\in\mathfrak m^2$, so the embedding is minimal.
For a singular ICIS, the Milnor number is positive \cite{Looijenga}.

Order the weights and define their product $P$ and the grading cutoff $a$ by
\begin{equation}\label{eq:notation}
\begin{gathered}
0<w_1\le\cdots\le w_N,\qquad p=w_1,\qquad h=w_N,\\
P=\prod_{i=1}^Nw_i,\qquad a={d_1}+{d_2}-{\sum_{i=1}^Nw_i}.
\end{gathered}
\end{equation}
A positive-weight scaling contracts every nonzero point towards
the origin. Thus isolation at the origin gives smoothness on
$X\setminus\{0\}$. The complete intersection ring is
Cohen--Macaulay and regular in codimension one, hence normal.

\subsection{Hilbert series and geometric genus}
Write $R_k$ for the weighted-degree-$k$ component of $R$.
For $x\in\R$, put $x_+=\max(x,0)$.

The Hilbert series and the geometric genus are related by
\begin{equation}\label{eq:hilbertgenus}
 H_R(t)=\sum_{k\ge0}(\dim_{\C}R_k)t^k
 =\frac{(1-t^{d_1})(1-t^{d_2})}{\prod_i(1-t^{w_i})},
 \qquad \pg=\sum_{0\le k\le a}[t^k]H_R(t).
\end{equation}
The Hilbert product follows by applying the multiplication exact sequence
successively to $f$ and $g$. For a graded module $V$ and an integer $b$,
the graded shift is defined by $V(b)_k=V_{k+b}$. The canonical module
of $R$ is $R(a)$. Morales' first $L^2$-plurigenus is the length of
$\omega_X/\pi_*\omega_Y$ \cite[Section~0.5.4]{M87}; his graded
formula \cite[Theorem~4.1]{M87}, together with
Lemma~\ref{lem:duality}, gives the genus sum in
\eqref{eq:hilbertgenus}. Its cutoff is closed: $a=0$ gives
$\pg=1$, and $a<0$ gives $\pg=0$.

Using that the Milnor fibre has Euler characteristic $1+(-1)^n\mu$,
the Greuel--Hamm formula gives
\begin{equation}\label{eq:GH}
 P\mu={d_1}{d_2}[z^{N-2}]
 \frac{\prod_i(1-w_iz)}{(1-{d_1}z)(1-{d_2}z)}+(-1)^{N-1}P;
\end{equation}
see \cite[Corollaries~2.2 and~3.8(b)]{GH78}.

\subsection{The Milnor divided difference}

Define
\[
 Q(t)=\prod_{i=1}^N(t-w_i).
\]

\begin{lemma}\label{lem:Milnor}
If ${d_1}<{d_2}$, then
\begin{equation}\label{eq:divdiff}
 {P\mu}=\frac{{d_1}Q({d_2})-{d_2}Q({d_1})}{{d_2}-{d_1}}.
\end{equation}
At ${d_1}={d_2}$, the continuous value is ${d_1}Q'({d_1})-Q({d_1})$.
\end{lemma}
\begin{proof}
For $0\le k\le N$, let $e_k(w_1,\ldots,w_N)$ be the sum of products of $k$ distinct weights, with $e_0(w_1,\ldots,w_N)=1$. Then
\[
 Q(t)=\sum_{k=0}^N(-1)^ke_k(w_1,\ldots,w_N)t^{N-k}.
\]
For an integer $j\ge2$,
\[
 \frac{{d_1}{d_2}^j-{d_2}{d_1}^j}{{d_2}-{d_1}}={d_1}{d_2}\sum_{i=0}^{j-2}{d_1}^i{d_2}^{j-2-i}.
\]
The linear term of $Q$ contributes zero to \eqref{eq:divdiff}, while the constant term contributes $-(-1)^NP=(-1)^{N-1}P$. Expanding the two geometric series in \eqref{eq:GH} gives these same terms. At ${d_1}={d_2}$, differentiating the numerator with respect to ${d_2}$ gives ${d_1}Q'({d_1})-Q({d_1})$, while the derivative of the denominator is one.
\end{proof}

\section{A convex bound from a finite Artin quotient}\label{sec:artin}
For $c>0$, let $U_c$ denote a random variable uniformly distributed on $[0,c]$. Random variables appearing together in a sum below are independent. We write $\Pr$ for probability on their product probability space. For $\eta\ge0$ define $\mathcal R_N(\eta;{d_1},{d_2})$ by the expression below; when it is applied to our singularity, take $\eta=({\sum_{i=1}^Nw_i}-p)/2$:
\begin{equation}\label{eq:H-R}
\mathcal R_N(\eta;{d_1},{d_2})=({d_1}+{d_2}-\eta)_+^N-({d_1}-\eta)_+^N-({d_2}-\eta)_+^N.
\end{equation}
The alternating expression in \eqref{eq:H-R} is a nonnegative integral, as the next lemma shows.

\begin{lemma}\label{lem:Artin}
For every $n\ge2$,
\begin{equation}\label{eq:Artin}
 \pg\le\frac{{d_1}{d_2}}{n!P}\E(U_{d_1}+U_{d_2}-\eta)_+^n
 =\frac{\mathcal R_N(\eta;{d_1},{d_2})}{N!P}.
\end{equation}
\end{lemma}
\begin{proof}
Normality implies that the local ring $R_{\mathfrak m}$ at the vertex is a domain.
The map $R\to R_{\mathfrak m}$ is injective: if $s\notin\mathfrak m$
and $su=0$, the product of the nonzero constant term of $s$ with
the lowest nonzero homogeneous term of $u$ cannot vanish.
Thus $R$ is a domain. Since $(f,g)\subset\mathfrak m^2$, the minimum-weight coordinate $x_1$ has a nonzero class in $R$ and is a nonzerodivisor.
Choose an integer $q>\max(0,a+p,{d_1}+{d_2}-\eta)$ divisible by $w_2,\ldots,w_N$. On $R/(x_1)$, the degree-$q$ linear system contains a pure power of every remaining coordinate, so it is base-point free on $\Proj(R/(x_1))$. Over the infinite field $\C$, a general section avoids the generic point of every component, including each isolated point. Each successive section therefore lowers the projective dimension by one, with a zero-dimensional scheme becoming empty.
Since $\dim\Proj(R/(x_1))=n-2$, after $n-1$ sections the common projective zero scheme is empty. Their affine quotient is finite-dimensional. Thus these sections are parameters; Cohen--Macaulayness makes them a regular sequence. Denote the quotient by these parameters and $x_1$ by $\mathcal A$.

Write $h_k=\dim_{\C}\mathcal A_k$. The Hilbert series and the total dimension are
\[
H_{\mathcal A}(t)=
\frac{(1-t^q)^{n-1}(1-t^{d_1})(1-t^{d_2})}{\prod_{i=2}^N(1-t^{w_i})},
\qquad
\ell=\sum_kh_k=\frac{pq^{n-1}{d_1}{d_2}}{P}.
\]
The length formula follows by cancelling the first-order zeros at $t=1$. Graded complete-intersection duality gives the socle degree, the largest integer with a nonzero graded component,
\[
{s_{\mathcal A}}=a+p+(n-1)q
\]
as follows. After eliminating $x_1$, the polynomial ring has canonical shift $-\sum_{i=2}^Nw_i$, and the Koszul resolution of the regular sequence of degrees ${d_1},{d_2},q,\ldots,q$ gives the canonical module $\mathcal A({s_{\mathcal A}})$. The canonical module of a finite graded algebra is its graded vector-space dual, whose degree-$j$ part is $\Hom_{\C}(\mathcal A_{-j},\C)$. Comparing degrees gives $h_k=h_{{s_{\mathcal A}}-k}$.
Define the integer-valued random variable $K$ by $\Pr(K=k)=h_k/\ell$ for $0\le k\le {s_{\mathcal A}}$.

The identity
\[
H_R(t)=\frac{H_{\mathcal A}(t)}{(1-t^p)(1-t^q)^{n-1}}
\]
and \eqref{eq:hilbertgenus}, followed by $k\mapsto {s_{\mathcal A}}-k$, give
\begin{equation}\label{eq:Artin-count}
\pg=\ell\,\E\#\{(i_1,\ldots,i_n)\in\Z_{\ge1}^{n}:
pi_1+q(i_2+\cdots+i_n)\le K\}.
\end{equation}
Indeed, the original nonnegative indices are increased by one after using the symmetry; the shift is $p+(n-1)q={s_{\mathcal A}}-a$.
Our choice of $q$ ensures $q>a+p$. If some $i_j\ge2$ with $j\ge2$, the left side of the inequality inside \eqref{eq:Artin-count} is at least $p+nq>{s_{\mathcal A}}$. Hence all $i_2,\ldots,i_n$ equal one. The remaining count is $\lfloor(K-(n-1)q)_+/p\rfloor$, which is at most $(K-(n-1)q)_+/p$. Therefore
\begin{equation}\label{eq:Artin-hinge}
\pg\le\frac{q^{n-1}{d_1}{d_2}}{P}\E(K-(n-1)q)_+.
\end{equation}
For the following calculation, let $z$ be real and close to zero. The moment-generating function of $U_c$ is $(\exp\!\left(cz\right)-1)/(cz)$, with its value at zero defined by continuity. Substituting $t=\exp(z)$ into the Hilbert product gives
\[
\begin{aligned}
&\frac{H_{\mathcal A}(\exp(z))}{\ell}
\prod_{i=2}^N\frac{\exp(w_i z)-1}{w_i z}\\
&\qquad=\frac{\exp(d_1z)-1}{d_1z}\frac{\exp(d_2z)-1}{d_2z}
\left(\frac{\exp(qz)-1}{qz}\right)^{n-1}.
\end{aligned}
\]
Thus there is equality of moment-generating functions in
\[
K+\sum_{i=2}^NU_{w_i}\ \overset{\mathrm{law}}=
U_{d_1}+U_{d_2}+\sum_{j=2}^nU_{q,j}.
\]
Here $U_{q,j}$ are independent copies of $U_q$. Compact support
makes the moment-generating functions determine the distributions.
Conditioning on $K$ and using $\sum_{i=2}^N\E U_{w_i}=\eta$,
Jensen's inequality gives
\[
\begin{aligned}
\E(K-(n-1)q)_+
&\leq\E\left(K+\sum_{i=2}^NU_{w_i}-\eta-(n-1)q\right)_+\\
&=\E\left(U_{d_1}+U_{d_2}+\sum_{j=2}^nU_{q,j}-\eta-(n-1)q\right)_+\\
&=\E\left(U_{d_1}+U_{d_2}-\eta-\sum_{j=2}^nU_{q,j}\right)_+.
\end{aligned}
\]
The last equality reflects each $U_{q,j}$ to $q-U_{q,j}$.
The initial choice also ensures $q>{d_1}+{d_2}-\eta$. For $z\le {d_1}+{d_2}-\eta$, the part of the positive orthant on which $(z-u_2-\cdots-u_n)_+$ is nonzero lies in $[0,q]^{n-1}$. The identity
\[
\int_0^\infty(z-t)_+^\alpha\,dt=\frac{z_+^{\alpha+1}}{\alpha+1}\qquad(\alpha>0)
\]
applied successively gives
\[
\int_{[0,q]^{n-1}}(z-u_2-\cdots-u_n)_+\,du_2\cdots du_n
=\frac{z_+^n}{n!}.
\]
Inserting this identity into \eqref{eq:Artin-hinge} cancels $q^{n-1}$ and proves the first inequality in \eqref{eq:Artin}. Integrating over $U_{d_1}$ and $U_{d_2}$ gives
\[
{d_1}{d_2}\,\E(U_{d_1}+U_{d_2}-\eta)_+^n
=\frac{\mathcal R_N(\eta;{d_1},{d_2})}{(n+1)(n+2)}.
\]
The possible fourth corner term is $(-\eta)_+^{n+2}=0$. Since $N=n+2$, this proves the second equality.
\end{proof}

\section{The range \texorpdfstring{${d_2}\ge2h$}{d2 >= 2h}}\label{sec:high}
The comparisons below apply for $n\ge2$; the final exponential estimate uses $n\ge5$. Define the positive polynomial in the equation degrees
\[
 {m_0}={d_1}{d_2}\sum_{k=0}^{N-2}{d_1}^k{d_2}^{N-2-k}.
\]
For ${d_1}<{d_2}$, it is $({d_1}{d_2}^N-{d_2}{d_1}^N)/({d_2}-{d_1})$; for ${d_1}={d_2}$, it is $(N-1){d_2}^N$.

\begin{lemma}\label{lem:highMilnor}
If ${d_2}\ge2h$, then
\begin{equation}\label{eq:highMilnor}
{d_1}\ge p+w_{N-1},\qquad
{P\mu}\ge {m_0}\frac{Q({d_2})}{{d_2}^N}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose ${d_1}<p+w_{N-1}$. A monomial of $f$ involving either of the two largest-weight variables has ordinary degree at least two, hence weighted degree at least $p+w_{N-1}$; such a monomial cannot occur. Thus $f$ and all its first derivatives vanish on their coordinate plane. The restriction of $g$ to this plane either vanishes identically or has a positive-dimensional zero germ. At its nonzero zeros the Jacobian of $(f,g)$ has rank at most one, contradicting isolation. This proves the first inequality.

For ${d_1}<{d_2}$, substituting \eqref{eq:divdiff} shows that the second inequality is equivalent to $Q({d_1})\le({d_1}/{d_2})^NQ({d_2})$. If ${d_1}\ge h$, all factors are nonnegative and
\[
\frac{{d_1}-w_i}{{d_2}-w_i}\le\frac {d_1}{d_2}
\]
for each $i$, which proves it. If ${d_1}<h$, the first inequality in \eqref{eq:highMilnor} shows that every weight except $h$ is strictly less than ${d_1}$. Consequently $Q({d_1})<0$, whereas $Q({d_2})>0$, and the conclusion follows again. At ${d_1}={d_2}$, Lemma~\ref{lem:Milnor} gives
\[
 {P\mu}=Q({d_2})\left(\sum_i\frac{{d_2}}{{d_2}-w_i}-1\right)
 \ge(N-1)Q({d_2})={m_0}\frac{Q({d_2})}{{d_2}^N}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:degrees}
For positive ${d_1}\le {d_2}$ and $N\ge4$,
\begin{equation}\label{eq:degrees}
 {m_0}\ge\frac{N-1}{2^N-2}\mathcal R_N(0;{d_1},{d_2}).
\end{equation}
\end{lemma}
\begin{proof}
Dividing \eqref{eq:degrees} by ${d_1}{d_2}$ and expanding $\mathcal R_N(0;{d_1},{d_2})$ reduces the assertion to
\[
\sum_{k=0}^{N-2}{d_1}^k{d_2}^{N-2-k}
\ge\frac{N-1}{2^N-2}
\sum_{k=0}^{N-2}\binom N{k+1}{d_1}^k{d_2}^{N-2-k}.
\]
For $0\le k\le N-2$, define the two sequences
\[
 a_k=\binom N{k+1},\qquad
 b_k=\frac{{d_1}^k{d_2}^{N-2-k}+{d_1}^{N-2-k}{d_2}^k}{2}.
\]
Both are symmetric about the centre. Moving from an endpoint towards the centre, $a_k$ increases and $b_k$ decreases, since
\[
b_k-b_{k+1}
=\frac{{d_2}-{d_1}}{2}\left({d_1}^k{d_2}^{N-3-k}-{d_1}^{N-3-k}{d_2}^k\right)\ge0
\quad\left(k\le\frac{N-3}{2}\right).
\]
Thus $(a_i-a_j)(b_i-b_j)\le0$ for every pair of indices. Summing and expanding gives
\[
(N-1)\sum_ka_kb_k
\le\left(\sum_ka_k\right)\left(\sum_kb_k\right).
\]
Symmetry gives $\sum a_kb_k=\sum a_k{d_1}^k{d_2}^{N-2-k}$ and $\sum b_k=\sum {d_1}^k{d_2}^{N-2-k}$, while $\sum a_k=2^N-2$. This proves the desired inequality.
\end{proof}

For integers $N\ge4$ and real $\tau\ge0$, define
\begin{equation}\label{eq:FN}
 F_N(\tau)=\frac{(2-\tau)_+^N-2(1-\tau)_+^N}{2^N-2}.
\end{equation}
This is the ratio of a shifted $(N-2)$nd moment of two independent unit uniforms to its unshifted value. In particular $F_N$ is convex on $[0,\infty)$, is positive on $[0,2)$, and vanishes on $[2,\infty)$.

\begin{lemma}\label{lem:momentratio}
For $0<{d_1}\le {d_2}$ and $\eta\ge0$,
\begin{equation}\label{eq:momentratio}
\frac{\mathcal R_N(\eta;{d_1},{d_2})}{\mathcal R_N(0;{d_1},{d_2})}\le F_N(\eta/{d_2}).
\end{equation}
\end{lemma}
\begin{proof}
Let $\varphi$ be the density of $U_{d_1}+U_{d_2}$ and $\psi$ that of $U_{d_2}+U_{d_2}'$, where $U_{d_2}'$ is an independent copy of $U_{d_2}$. On the support of $\varphi$,
\[
\frac{\psi(s)}{\varphi(s)}=
\begin{cases}
{d_1}/{d_2},&0<s<{d_1},\\
s/{d_2},&{d_1}\le s\le {d_2},\\
\dfrac {d_1}{d_2}\dfrac{2{d_2}-s}{{d_1}+{d_2}-s},&{d_2}<s<{d_1}+{d_2}.
\end{cases}
\]
This ratio is nondecreasing. On the last interval its derivative is ${d_1}({d_2}-{d_1})/({d_2}({d_1}+{d_2}-s)^2)\ge0$. Any mass of $\psi$ beyond the support of $\varphi$ is at its upper end.
Multiply both densities by $s^{N-2}$ and normalize each to have integral one. Their density ratio remains nondecreasing. The difference of the normalized densities changes sign at most once, from negative to positive. For an increasing test function, subtracting its value at the crossing therefore proves that its integral against the second density is at least its integral against the first. If the densities coincide, the assertion is immediate.
Apply this observation to the increasing function $s\mapsto(1-\eta/s)_+^{N-2}$ for $s>0$. Its two expectations are the corresponding shifted-to-unshifted moment ratios. The rectangle integral in Lemma~\ref{lem:Artin} identifies the first ratio with the left side of \eqref{eq:momentratio}; scaling the equal-uniform sum by ${d_2}$ identifies the second with $F_N(\eta/{d_2})$.
\end{proof}

\begin{lemma}\label{lem:decay}
Set $\gamma_N=N(2^{N-1}-2)/(2^N-2)$ for $N\ge4$. For $\tau\ge0$,
\begin{equation}\label{eq:decay}
 F_N(\tau)\le \exp\!\left(-\gamma_N\tau\right).
\end{equation}
Moreover $-(\log F_N)'(\tau)\ge\gamma_N$ for $0\le\tau<2$.
\end{lemma}
\begin{proof}
For $0\le\tau<1$, set $q=(1-\tau)/(2-\tau)\in[0,1/2]$. Differentiation of \eqref{eq:FN} yields
\[
-\frac{d}{d\tau}\log F_N(\tau)
=\frac{N}{2-\tau}\frac{1-2q^{N-1}}{1-2q^N}.
\]
The derivative of the second factor with respect to $q$ is
\[
-\frac{2q^{N-2}\bigl((N-1)-Nq+2q^N\bigr)}{(1-2q^N)^2}\le0,
\]
because $(N-1)-Nq\ge(N-2)/2>0$. As $\tau$ increases, $q$ decreases, so both positive factors in the logarithmic derivative increase. Their product is at least its value at $\tau=0$, namely $\gamma_N$. For $1\le\tau<2$, the logarithmic derivative is $N/(2-\tau)\ge\gamma_N$. Integrate from zero, using $F_N(0)=1$. For $\tau\ge2$, \eqref{eq:decay} follows from $F_N(\tau)=0$.
\end{proof}

\begin{proposition}\label{prop:high5}
If $n\ge5$ and ${d_2}\ge2h$, then
\[
 \mu>\exp\!\left(8{\sum_{i=1}^Nw_i}/(105{d_2})\right)C_{n,2}\pg.
\]
\end{proposition}
\begin{proof}
Since $p\le {\sum_{i=1}^Nw_i}/N$, one has $\eta\ge(N-1){\sum_{i=1}^Nw_i}/(2N)$. Set $\kappa_N=(N-1)(2^{N-1}-2)/(2(2^N-2))$. Lemmas~\ref{lem:momentratio} and \ref{lem:decay} give
\[
\frac{\mathcal R_N(\eta;{d_1},{d_2})}{\mathcal R_N(0;{d_1},{d_2})}\le \exp\!\left(-\kappa_N{\sum_{i=1}^Nw_i}/{d_2}\right).
\]
On the other hand, concavity of $\log(1-x)$ gives its chord bound $\log(1-x)\ge-2(\log2)x$ for $0\le x\le1/2$. Since $w_i/{d_2}\le1/2$,
\[
\frac{Q({d_2})}{{d_2}^N}\ge \exp\!\left(-2(\log2){\sum_{i=1}^Nw_i}/{d_2}\right).
\]
The quantity $\kappa_N=(N-1)(1/2-1/(2^N-2))/2$ increases with $N$. For $N\ge7$,
\[
\kappa_N\ge\kappa_7=\frac{31}{21},\qquad 2\log2<\frac75.
\]
The last comparison follows from
\[
\exp\!\left(7/10\right)>\sum_{j=0}^4\frac{(7/10)^j}{j!}
=\frac{482921}{240000}>2.
\]
Thus $\kappa_N-2\log2>8/105$. Combining Lemmas~\ref{lem:Artin}, \ref{lem:highMilnor}, and \ref{lem:degrees}, we obtain
\[
\begin{aligned}
C_{n,2}\pg
&\le\frac{N-1}{(2^N-2)P}\mathcal R_N(\eta;{d_1},{d_2})
\le\frac{{m_0}}{P}\exp\!\left(-\kappa_N{\sum_{i=1}^Nw_i}/{d_2}\right),\\
\mu&\ge\frac{{m_0}}{P}\exp\!\left(-2(\log2){\sum_{i=1}^Nw_i}/{d_2}\right).
\end{aligned}
\]
If $\pg>0$, these inequalities imply the claimed strict estimate. If $\pg=0$, the last displayed lower bound proves $\mu>0$, which gives the same conclusion.
\end{proof}

\section{The range \texorpdfstring{${d_2}<2h$}{d2 < 2h}}\label{sec:low}

\subsection{Coordinates forced by isolation}

\begin{lemma}\label{lem:lowcoordinates}
Suppose $n\ge3$ and ${d_2}<2h$. There are weighted polynomial coordinates ${z_0},x,y,z_1,\ldots,z_m$, where $m=n-1$, such that
\begin{equation}\label{eq:lowcoordinates}
\begin{gathered}
 f={z_0}x+P_0(x,y,z_1,\ldots,z_m),\qquad
 g={z_0}y+Q_0(x,y,z_1,\ldots,z_m),\\
 \wt({z_0})=h,\quad\wt(x)=s,\quad\wt(y)=t,\quad\wt(z_i)=b_i,\\
 ({d_1},{d_2})=(h+s,h+t),\qquad0<s\le t<h,\qquad0<b_i\le h.
\end{gathered}
\end{equation}
Put $u=\sum_{i=1}^m b_i$. Then $a=h-u$. If $u\le h$, isolation also implies
\begin{equation}\label{eq:remainingaxis}
 2\max_i b_i\le h+t.
\end{equation}
\end{lemma}
\begin{proof}
Choose a variable ${z_0}$ of weight $h$. Neither equation contains ${z_0}^2$, since both degrees are less than $2h$, and neither contains a linear term. Hence the ${z_0}$-axis lies in $X$. Write the coefficients of ${z_0}$ in $f,g$ as $g_1,g_2$. Along the punctured axis, the Jacobian has rank two; its transverse rows are the linear parts of $g_1,g_2$, multiplied by the nonzero axis coordinate. These linear parts are therefore independent.
Their positive weights are $s={d_1}-h$ and $t={d_2}-h$, with $0<s\le t<h$.

Take $g_1,g_2$ as the new coordinates $x,y$ and complete their linear parts to bases in the respective weight spaces. A nonlinear monomial of a given positive weight involves only variables of strictly smaller weights. The resulting coordinate change is therefore triangular with respect to weight, after invertible linear changes inside each weight space. Successive solution in increasing weight gives a polynomial inverse. This proves \eqref{eq:lowcoordinates}; its equation degrees also give $a=h-u$.
Assume $u\le h$, choose $b=b_{i_0}=\max b_i$, and suppose $h+t<2b$. Both equation degrees are strictly greater than $b$ and less than $2b$, so both equations vanish on the $z_{i_0}$-axis. A nonzero first derivative of $g$ on this axis would have to come from a product of the axis variable with another coordinate. The weight of the latter must be
\[
 h+t-b\ge t+\sum_{i\ne i_0}b_i.
\]
Since $m\ge2$, this is strictly larger than $s,t$ and each other $b_i$, but is less than $b$ and $h$. There is no such coordinate. Terms involving higher powers of $z_{i_0}$ cannot contribute, because ${d_2}<2b$. The second Jacobian row is therefore zero on the punctured axis, contradicting isolation. This proves \eqref{eq:remainingaxis}.
\end{proof}
If $u>h$, then $a<0$ and $\pg=0$ by \eqref{eq:hilbertgenus}; the desired inequalities follow from $\mu>0$. We may therefore assume $u\le h$ for the rest of this section. The least weight is still $p=\min(s,t,b_1,\ldots,b_m)$.

\subsection{A simplex bound}

Since $a=h-u<h<{d_1}\le {d_2}$, the Hilbert truncation contains neither the coordinate ${z_0}$ nor a relation from either equation. Consequently
\begin{equation}\label{eq:simplexcount}
\pg=\#\{(i,j,k_1,\ldots,k_m)\in\mathbb Z_{\ge0}^{m+2}:
si+tj+\textstyle\sum_{\ell=1}^m b_\ell k_\ell\le h-u\}.
\end{equation}
To compare this count with the midpoint of the two equation degrees, define
\begin{equation}\label{eq:midpointnotation}
v=\frac{s+t}{2},\qquad \varepsilon=\frac{t-s}{2},\qquad
c=h+v,\qquad \lambda=c-\frac{u-p}{2}.
\end{equation}
Here $\lambda$ is the intercept in the simplex integral below.
We have $0\le \varepsilon<v<h$ and $\lambda>0$.

\begin{lemma}\label{lem:simplex}
Under the preceding assumptions,
\begin{equation}\label{eq:simplexbound}
\pg\le\frac{\lambda^{m+2}}{(m+2)!\,st\prod_i b_i}.
\end{equation}
\end{lemma}
\begin{proof}
Sum first over a coordinate of weight $p$ in \eqref{eq:simplexcount}. Denote the other $m+1$ weights by $c_1,\ldots,c_{m+1}$. For fixed nonnegative integer indices $j_1,\ldots,j_{m+1}$, the number of possible first coordinates, when the residual bound is nonnegative, is
\[
\left\lfloor\frac{h-u-\sum_\ell c_\ell j_\ell}{p}\right\rfloor+1
\le\frac{(h-u+p-\sum_\ell c_\ell j_\ell)_+}{p}.
\]
When the residual bound is negative, the count is zero and the same upper bound remains valid.
The positive part of an affine function is convex. On each unit cube centred at a nonnegative integer lattice point, Jensen's inequality bounds its value at the centre by its average over the cube. These cubes fill $[-1/2,\infty)^{m+1}$. Translating this region to the positive orthant changes the constant term to
\[
 h-u+p+\frac12\sum_\ell c_\ell
 =h+\frac{s+t-u+p}{2}=\lambda.
\]
Changing each integration variable by its corresponding weight and integrating successively gives
\[
\int_{\mathbb R_{\ge0}^{m+1}}(\lambda-\sum_\ell c_\ell x_\ell)_+\,dx
=\frac{\lambda^{m+2}}{(m+2)!\prod_\ell c_\ell}.
\]
Multiplying by $1/p$ proves \eqref{eq:simplexbound}.
\end{proof}

\subsection{A midpoint identity for the Milnor numerator}

Define the polynomial
\[
 S(z)=\prod_{i=1}^m(h+z-b_i).
\]

\begin{lemma}\label{lem:midpoint}
In the coordinates \eqref{eq:lowcoordinates},
\begin{equation}\label{eq:midpointidentity}
\begin{split}
\frac {P\mu}h={}&(h^2+2hv+2v^2-2\varepsilon^2)\frac{S(s)+S(t)}2\\
&+h(cv+\varepsilon^2)\frac{S(t)-S(s)}{t-s},
\end{split}
\end{equation}
where the difference quotient is $S'(v)$ when $s=t$. Moreover,
\begin{equation}\label{eq:midpointlower}
 \frac {P\mu}h>c^2S(v).
\end{equation}
\end{lemma}
\begin{proof}
From \eqref{eq:lowcoordinates},
\[
Q(h+t)=ht(h+t-s)S(t),\qquad
Q(h+s)=hs(h+s-t)S(s).
\]
Insert these expressions into \eqref{eq:divdiff}. The numerator of ${P\mu}/h$ is
\[
(h+s)t(h+t-s)S(t)-(h+t)s(h+s-t)S(s).
\]
The sum and difference of its two scalar coefficients are
\begin{align*}
(h+s)t(h+t-s)+(h+t)s(h+s-t)&=2h(cv+\varepsilon^2),\\
(h+s)t(h+t-s)-(h+t)s(h+s-t)&=(t-s)(h^2+2hv+2v^2-2\varepsilon^2).
\end{align*}
Splitting the numerator into its symmetric and antisymmetric parts and dividing by $t-s$ proves \eqref{eq:midpointidentity}. Continuity gives the case $s=t$.
Because $h-b_i\ge0$, the coefficients of $S$ in powers of $z$ are nonnegative. Thus $S$ and $S'$ are convex on $[0,\infty)$. Their midpoint estimates give
\[
\frac{S(s)+S(t)}2\ge S(v),\qquad
\frac{S(t)-S(s)}{t-s}
=\frac1{t-s}\int_s^tS'(z)\,dz\ge S'(v)
\]
when $s<t$, with the second expression interpreted by continuity if $s=t$. Also
\[
\frac{S'(v)}{S(v)}=\sum_i\frac1{c-b_i}\ge\frac mc.
\]
The two coefficients in \eqref{eq:midpointidentity} are positive: the first equals $h^2+h(s+t)+2st$, and the second is $h(cv+\varepsilon^2)$. Hence
\[
\frac {P\mu}h\ge
\left(h^2+2hv+2v^2-2\varepsilon^2+hmv+\frac{hm\varepsilon^2}{c}\right)S(v).
\]
The expression in parentheses minus $c^2$ is at least
\[
v^2-2\varepsilon^2+hmv\ge v(hm-v)>0,
\]
since $\varepsilon<v<h$ and $m\ge2$. This proves \eqref{eq:midpointlower}.
\end{proof}

\begin{proposition}\label{prop:low4}
If $n\ge4$ and ${d_2}<2h$, then
\[
 \mu>\exp\!\left(u/(60c)\right)(n+1)!\pg>C_{n,2}\pg
\]
when $\pg>0$, and $\mu>0$ when $\pg=0$.
\end{proposition}
\begin{proof}
Assume $u\le h$; the case $u>h$ has $\pg=0$. By \eqref{eq:remainingaxis},
\[
\frac{b_i}{c}\le\frac{h+t}{2h+s+t}<\frac23;
\]
the strict inequality follows from $t<h$. The chord bound for $\log(1-x)$ on $[0,2/3]$ therefore gives
\[
\frac{S(v)}{c^m}=\prod_i\left(1-\frac{b_i}{c}\right)
\ge\exp\left(-\frac{3\log3}{2}\frac uc\right).
\]
Since $p\le u/m$ and $1-x\le \exp\!\left(-x\right)$,
\[
\left(\frac{\lambda}{c}\right)^{m+2}
\le\exp\left(-\frac{(m+2)(m-1)}{2m}\frac uc\right).
\]
For $m\ge3$, $(m+2)(m-1)/(2m)\ge5/3$, whereas $(3/2)\log3<33/20$, because
\[
\exp\!\left(11/10\right)>\sum_{j=0}^5\frac{(11/10)^j}{j!}
=\frac{36015101}{12000000}>3.
\]
The difference between these two rates exceeds $5/3-33/20=1/60$. Lemma~\ref{lem:midpoint} yields
\[
\frac {P\mu}h>c^{m+2}\exp\left(-\frac{3\log3}{2}\frac uc\right)
>\exp\!\left(u/(60c)\right)\lambda^{m+2}.
\]
Now $P=hst\prod_i b_i$ and $m+2=n+1$, so Lemma~\ref{lem:simplex} proves the factorial estimate.

For $N=n+2\ge6$, $2^N-2>N(N-1)$, which is equivalent to $(n+1)!>C_{n,2}$. At $N=6$ this is $62>30$. If it holds at $N$, then
\[
2^{N+1}-2=2(2^N-2)+2>2N(N-1)+2>N(N+1),
\]
where the last inequality follows from $(N-1)(N-2)>0$. This proves the comparison of constants and the proposition.
\end{proof}

\section{The high-degree range in dimension four}\label{sec:four}

For $N=6$, we compare $F_6$ with a product in the weights.

\begin{lemma}\label{lem:fourproduct}
Let $0<\rho\le y_i\le1/2$ for $1\le i\le6$, and suppose at least one $y_i$ equals $\rho$. Then
\begin{equation}\label{eq:fourproduct}
\prod_{i=1}^6(1-y_i)>F_6\left(\frac{\sum_i y_i-\rho}{2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Fix a coordinate equal to $\rho$. The left side of \eqref{eq:fourproduct} is affine in each other coordinate separately, and $F_6$ is convex by its moment representation following \eqref{eq:FN}. Thus the left side minus the right side is separately concave in the other five coordinates. On an interval, a concave function is bounded below by its linear interpolation between the endpoints.
Applying this fact successively reduces the inequality to the vertices where each of those coordinates is $\rho$ or $1/2$.

Let $k$ be the number of coordinates equal to $1/2$, so $0\le k\le5$. All other $6-k$ coordinates equal $\rho$. With $\tau=((5-k)\rho+k/2)/2$, we have
\[
 \prod_i(1-y_i)=2^{-k}(1-\rho)^{6-k},\qquad
 2-\tau=2-\frac k4-\frac{5-k}{2}\rho.
\]
For $k\ge1$, the bound $F_6(\tau)\le(2-\tau)^6/62$ shows that it suffices to prove
\begin{equation}\label{eq:fourscalar}
 2^k\frac{\bigl(2-k/4-(5-k)\rho/2\bigr)^6}{(1-\rho)^{6-k}}<62.
\end{equation}
For $k=1$, the logarithmic derivative of $2(7/4-2\rho)^6/(1-\rho)^5$ is
\[
-\frac{12}{7/4-2\rho}+\frac5{1-\rho}
=\frac{2\rho-13/4}{(7/4-2\rho)(1-\rho)}<0.
\]
Its maximum on $[0,1/2]$ is its value at zero:
\[
2(7/4)^6=\frac{117649}{2048}<62.
\]
For $2\le k\le5$, the logarithmic derivative of the expression in \eqref{eq:fourscalar} is
\[
\frac{(6-k)(k-2)/4-k(5-k)(1-\rho)/2}
{(1-\rho)(2-k/4-(5-k)\rho/2)}.
\]
Its denominator is positive and its numerator is nondecreasing in $\rho$, so the maximum of the expression in \eqref{eq:fourscalar} occurs at an endpoint. At $\rho=1/2$ the expression is $64(3/4)^6=729/64<62$. At $\rho=0$ it is $2^k(2-k/4)^6$. As a function of real $k\in[2,5]$, the latter has logarithmic derivative $\log2-6/(8-k)<0$. Its maximum is therefore $729/16<62$, attained at $k=2$.
It remains to treat $k=0$, for which $\tau=5\rho/2$. If $0<\rho\le1/10$, Lemma~\ref{lem:decay} gives $-(\log F_6)'\ge90/31$, and hence
\[
\frac{d}{d\rho}\log\frac{(1-\rho)^6}{F_6(5\rho/2)}
\ge\frac{225}{31}-\frac6{1-\rho}
\ge\frac{225}{31}-\frac{20}{3}>0.
\]
The ratio equals one at $\rho=0$, so it is strictly greater than one in this interval. If $1/10\le\rho\le1/2$, then
\[
\frac{2-5\rho/2}{1-\rho}\le\frac{35}{18},\qquad
35^6=1838265625<2108757888=62\cdot18^6.
\]
It follows that $F_6(5\rho/2)\le(2-5\rho/2)^6/62<(1-\rho)^6$. Successive concavity interpolation proves \eqref{eq:fourproduct} throughout the cube.
\end{proof}

\begin{proposition}\label{prop:fourhigh}
If $n=4$ and ${d_2}\ge2h$, then $\mu>(1800/31)\pg$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:fourproduct} with $y_i=w_i/{d_2}$ and $\rho=p/{d_2}$. Its argument of $F_6$ is $\eta/{d_2}$. Lemmas~\ref{lem:highMilnor}, \ref{lem:degrees}, and \ref{lem:momentratio} give
\[
\begin{aligned}
P\mu&\ge {m_0}\prod_i(1-w_i/{d_2})
>{m_0}F_6(\eta/{d_2})\\
&\ge\frac5{62}\mathcal R_6(\eta;{d_1},{d_2}).
\end{aligned}
\]
Since $C_{4,2}/6!=5/62$, Lemma~\ref{lem:Artin} proves the assertion.
\end{proof}

\section{The high-degree range in dimension three}\label{sec:threehigh}

Let $\boldsymbol v=(p,v_2,v_3,v_4,v_5)$ be a list of five positive real weights. For $0\le j\le5$, let $e_j(\boldsymbol v)$ be the sum of products of $j$ distinct entries, with $e_0(\boldsymbol v)=1$. Define
\begin{equation}\label{eq:threecomparison}
\begin{split}
\mathcal M({d_1},{d_2};\boldsymbol v)
={}&{d_1}{d_2}\bigl\{{d_1}^3+{d_1}^2{d_2}+{d_1}{d_2}^2+{d_2}^3\\
&-e_1(\boldsymbol v)({d_1}^2+{d_1}{d_2}+{d_2}^2)
\\
&+e_2(\boldsymbol v)({d_1}+{d_2})-e_3(\boldsymbol v)\bigr\}
+e_5(\boldsymbol v),\\
\Phi({d_1},{d_2};\boldsymbol v)
={}&30\mathcal M({d_1},{d_2};\boldsymbol v)\\
&-4\mathcal R_5\left(\frac{v_2+v_3+v_4+v_5}{2};{d_1},{d_2}\right).
\end{split}
\end{equation}
The polynomial $\mathcal M$ is the dimension-three Milnor numerator in \eqref{eq:GH}. These expressions will also be used for weight lists that satisfy only the numerical inequalities below.

\begin{lemma}\label{lem:threevertices}
Suppose $0<p$, $2p\le {d_1}\le {d_2}$, and put $b={d_2}/2$ and $q=\min(b,{d_1}-p)$. If
\[
 p\le v_2,v_3,v_4\le q,\qquad p\le v_5\le b,
\]
then $\Phi({d_1},{d_2};\boldsymbol v)$ is at least the minimum of its values on the five lists below. An exponent on an entry specifies its number of repetitions; the order of the last four entries is immaterial:
\[
 (p,p,p,p,p),\qquad
 (p^{\,k+1},q^{\,3-k},b)\quad(0\le k\le3).
\]
\end{lemma}
\begin{proof}
The polynomial $\mathcal M$ is affine in each weight separately. By Lemma~\ref{lem:Artin},
\[
 \mathcal R_5(\eta;{d_1},{d_2})=20{d_1}{d_2}\,\E(U_{d_1}+U_{d_2}-\eta)_+^3.
\]
This is convex in $\eta$, since the positive part of a cube is convex. Thus $\Phi$ is concave in each of $v_2,v_3,v_4,v_5$ separately. Repeatedly using the chord inequality on their intervals bounds its value below by the minimum of its values at the vertices of the box.
A vertex with last entry $b$ is one of the four displayed lists. At a vertex with last entry $p$, all other entries are $p$ or $q$. If at least one is $q$, vary one such entry on $[p,b]$, keeping the others fixed. Concavity bounds that value below by the minimum of the two endpoint values. By symmetry in the last four entries, the endpoint $b$ gives a displayed list, while the endpoint $p$ reduces the number of entries equal to $q$. Induction ends at the all-$p$ list.
Throughout this argument the first entry remains $p$, so the shift in \eqref{eq:threecomparison} is affine in every varied coordinate.
\end{proof}

\begin{lemma}\label{lem:threeendpoints}
Under the hypotheses of Lemma~\ref{lem:threevertices}, each of its five endpoint values is at least $142p^5$.
\end{lemma}
\begin{proof}
For the all-$p$ list, differentiation in ${d_2}$ gives
\begin{align*}
\frac{1}{10{d_1}}\frac{\partial\Phi}{\partial {d_2}}
={}&4({d_2}-{d_1})^3+(9{d_1}+3p)({d_2}-{d_1})^2\\
&+(4{d_1}^2+24{d_1}p-36p^2)({d_2}-{d_1})\\
&+p(22{d_1}^2-54{d_1}p+34p^2).
\end{align*}
All terms are nonnegative for ${d_2}\ge {d_1}\ge2p$: the last two coefficients can be written as
\[
4({d_1}-2p)^2+40p({d_1}-2p)+28p^2,
\qquad
22({d_1}-2p)^2+34p({d_1}-2p)+14p^2.
\]
Hence the minimum in ${d_2}\ge {d_1}$ occurs at ${d_2}={d_1}$. Substitution there gives
\begin{align*}
\Phi({d_1},{d_1};(p,p,p,p,p))
={}&142p^5+560p^4({d_1}-2p)+820p^3({d_1}-2p)^2\\
&+520p^2({d_1}-2p)^3+110p({d_1}-2p)^4
\ge142p^5.
\end{align*}
It remains to treat $(p^{k+1},q^{3-k},b)$ for $k\in\{0,1,2,3\}$. In the following expansions, $\Phi$ and $\mathcal M$ are evaluated at $(d_1,d_2;(p^{k+1},q^{3-k},b))$. We use the following boundary polynomial, for $\delta\ge0$:
\begin{equation}\label{eq:threeboundary}
\begin{split}
4\mathcal T_k(p,\delta)={}&568p^5+(2560+200k)p^4\delta\\
&+\{4240+20k(47-k)\}p^3\delta^2\\
&+\{3440+1200k+20k^2(3-k)\}p^2\delta^3\\
&+\{1400+k(630-10k^2-5k^3)+55k^2\}p\delta^4\\
&+\{224+k(136-15k^2)+10k^2+k^4(5-k)\}\delta^5.
\end{split}
\end{equation}
The factors in braces are positive: on $0\le k\le3$,
\[
630-10k^2-5k^3\ge405,\qquad
136-15k^2\ge1,
\]
and every other displayed factor is nonnegative. Consequently
\begin{equation}\label{eq:threeboundarybound}
 \mathcal T_k(p,\delta)\ge142p^5.
\end{equation}

The symmetric sums are obtained from the generating product
\begin{equation}\label{eq:threeelementary}
 \sum_{j=0}^5e_j(\boldsymbol v)z^j
 =(1+pz)^{k+1}(1+qz)^{3-k}(1+bz).
\end{equation}
More explicitly,
\begin{align*}
e_1={}&(k+1)p+(3-k)q+b,\\
e_2={}&\binom{k+1}{2}p^2+(k+1)(3-k)pq+\binom{3-k}{2}q^2\\
&+b\{(k+1)p+(3-k)q\},\\
e_3={}&\binom{k+1}{3}p^3+\binom{k+1}{2}(3-k)p^2q
+(k+1)\binom{3-k}{2}pq^2+\binom{3-k}{3}q^3\\
&+b\left\{\binom{k+1}{2}p^2+(k+1)(3-k)pq+\binom{3-k}{2}q^2\right\},\\
e_5={}&p^{k+1}q^{3-k}b.
\end{align*}
Here $e_j$ means $e_j(\boldsymbol v)$ for this displayed weight list. If $\eta=(kp+(3-k)q+b)/2$, then $\eta\le {d_2}$. Formula~\eqref{eq:threecomparison} therefore gives
\begin{equation}\label{eq:threeomit}
 \Phi-4({d_1}-\eta)_+^5
 =30\mathcal M-4\{({d_1}+{d_2}-\eta)^5-({d_2}-\eta)^5\}.
\end{equation}
We expand this expression in the nonnegative gaps between the endpoints.
The fifth-power difference in this expansion is evaluated by
\[
 ({d_1}+{d_2}-\eta)^5-({d_2}-\eta)^5
 =\sum_{j=1}^5\binom5j {d_1}^j({d_2}-\eta)^{5-j}.
\]

Suppose first that ${d_1}\le p+b$. Then $q={d_1}-p$. Write $\delta=q-p\ge0$ and $\zeta=b-q\ge0$, so ${d_1}=2p+\delta$ and ${d_2}=2(p+\delta+\zeta)$. Expanding \eqref{eq:threeelementary} in \eqref{eq:threeomit} gives
\begin{equation}\label{eq:threelowendpoint}
\begin{split}
\Phi-4({d_1}-\eta)_+^5
={}&\mathcal T_k(p,\delta)\\
&+\frac{5\zeta}{4}\bigl[
 \{264+k(106-10k^2-k)+k^4\}\delta^4\\
&\qquad+\{1320+12k(31-2k-k^2)\}p\delta^3\\
&\qquad+\{2328+12k(31-3k)\}p^2\delta^2\\
&\qquad+(1704+72k)p^3\delta+408p^4\bigr]\\
&+\frac{15\zeta^2}{2}(\delta+2p)\\
&\qquad{}\cdot\bigl[\{92+k(18-5k)\}\delta^2+(168+4k)p\delta+64p^2\bigr]\\
&+15\zeta^3(\delta+2p)\{(39-k)\delta+30p\}
+\frac{555\zeta^4}{4}(\delta+2p).
\end{split}
\end{equation}
Here \eqref{eq:threeboundary} is the constant term, obtained by setting $\zeta=0$. Every remaining term is nonnegative, because
\[
106-10k^2-k\ge13,\quad
31-2k-k^2\ge16,\quad
31-3k\ge22,\quad 18-5k\ge3.
\]
Together with \eqref{eq:threeboundarybound}, this proves the required lower bound in this range.

Suppose next that ${d_1}\ge p+b$. Now $q=b$. Write $\delta=b-p\ge0$ and $x={d_1}-p-b$. The condition ${d_1}\le {d_2}=2b$ gives $0\le x\le \delta$. The same generating product yields
\begin{equation}\label{eq:threehighendpoint}
\begin{split}
\Phi-4({d_1}-\eta)_+^5
={}&\mathcal T_k(p,\delta)\\
&+\frac{5x}{4}\bigl[
 \{80+k(32-k^3)\}\delta^4\\
&\qquad+\{400+8k(17-k^2)\}p\delta^3\\
&\qquad+\{816+24k(7-k)\}p^2\delta^2
+(736+32k)p^3\delta+224p^4\bigr]\\
&+5x^2\bigl[
 \{16+k(6-k^2)\}\delta^3
+\{84+6k(3-k)\}p\delta^2\\
&\qquad+132p^2\delta+56p^3\bigr]\\
&+10x^3\bigl[
 \{8+k(2-k)\}\delta^2+(26-2k)p\delta+14p^2\bigr]\\
&+10x^4\{(4-k)\delta+2p\}-4x^5.
\end{split}
\end{equation}
The coefficients of $x,x^2,x^3$ are nonnegative. Indeed,
\[
32-k^3\ge5,\qquad17-k^2\ge8,
\]
\[
16+k(6-k^2)\ge16-3k\ge7,
\qquad 8+k(2-k)\ge5;
\]
the last inequality follows from concavity in $k$ and its endpoint values $8$ and $5$. Finally, $x\le \delta$ gives
\[
10x^4\{(4-k)\delta+2p\}-4x^5
\ge x^4(6\delta+20p)\ge0.
\]
Equation~\eqref{eq:threeboundarybound} completes this range. The two ranges include their common boundary ${d_1}=p+b$.
\end{proof}

\begin{proposition}\label{prop:threehigh}
If $n=3$ and ${d_2}\ge2h$, then
\[
 \mu-16\pg\ge\frac{71p^5}{15P}>0.
\]
\end{proposition}
\begin{proof}
Lemma~\ref{lem:highMilnor} gives ${d_1}\ge p+w_4\ge2p$. Put $b={d_2}/2$ and $q=\min(b,{d_1}-p)$. The ordered actual weights satisfy
\[
 p\le w_2,w_3,w_4\le q,\qquad p\le w_5=h\le b.
\]
Lemmas~\ref{lem:threevertices} and \ref{lem:threeendpoints} give
\[
30P\mu-4\mathcal R_5(\eta;{d_1},{d_2})\ge142p^5,
\qquad \eta=({\sum_{i=1}^Nw_i}-p)/2.
\]
By Lemma~\ref{lem:Artin}, $\pg\le\mathcal R_5(\eta;{d_1},{d_2})/(120P)$. Division by $30P$ proves the assertion.
\end{proof}
\section{The low-degree range in dimension three}\label{sec:three}

Suppose $n=3$ and ${d_2}<2h$. Use the coordinates and notation of
Section~\ref{sec:low}; in particular, $m=2$, $u=b_1+b_2$, and
$c=h+(s+t)/2$. The case $u>h$ has $\pg=0$. Otherwise
Lemmas~\ref{lem:simplex} and \ref{lem:midpoint} give
\begin{equation}\label{eq:threelowinputs}
\frac {P\mu}h>c^2(c-b_1)(c-b_2),\qquad
\pg\le\frac{\lambda^4}{24stb_1b_2},\qquad \lambda=c-\frac{u-p}{2}.
\end{equation}

\begin{proposition}\label{prop:threelow}
If $n=3$ and ${d_2}<2h$, then $\mu\ge16\pg+1$.
\end{proposition}
\begin{proof}
Assume $u\le h$. Then $0<u<c$, \eqref{eq:remainingaxis} gives $b_1,b_2<2c/3$, and $p\le u/2$ gives
\[
 (\lambda/c)^4\le\left(1-\frac{u}{4c}\right)^4.
\]
Since $b_1b_2\ge0$,
\[
\frac{(c-b_1)(c-b_2)}{c^2}\ge1-\frac uc
\qquad(0\le u\le2c/3).
\]
For $2c/3\le u\le c$, the inequality $(2c/3-b_1)(2c/3-b_2)\ge0$ instead gives
\[
\frac{(c-b_1)(c-b_2)}{c^2}\ge\frac59-\frac{u}{3c}.
\]
Subtract $(2/3)(1-u/(4c))^4$ from each affine lower bound on its interval. Each difference has second derivative $-(1-u/(4c))^2/(2c^2)\le0$, so its minimum occurs at an endpoint. At $u=0,2c/3,c$, respectively, these differences are
\[
\frac13,\qquad\frac{23}{1944},\qquad\frac{13}{1152},
\]
which are positive. Consequently
\[
 \frac{(c-b_1)(c-b_2)}{c^2}>\frac23(\lambda/c)^4.
\]
Use \eqref{eq:threelowinputs} and $P=hstb_1b_2$ to obtain
\[
 \mu>\frac{2\lambda^4}{3stb_1b_2}\ge16\pg.
\]
Both $\mu$ and $16\pg$ are integers. The case $u>h$ follows from $\pg=0$ and $\mu>0$.
\end{proof}

\begin{proof}[Proof of Theorem C]
For $n=3$, Propositions~\ref{prop:threehigh} and
\ref{prop:threelow} give the result in the complementary ranges
$d_2\geq2h$ and $d_2<2h$. For $n=4$, these ranges are covered
by Propositions~\ref{prop:fourhigh} and \ref{prop:low4}.
For $n\geq5$, use Propositions~\ref{prop:high5} and \ref{prop:low4}.
In dimension three, the integrality of $\mu$ and $16\pg$ gives
$\mu\geq16\pg+1$.
\end{proof}

\section{An intersection of two quintics}\label{sec:surfaceconstant}

Choosing a nonempty proper subset of a $k$-element set and
identifying it with its complement gives $S(k,2)=2^{k-1}-1$. Thus the corrected complete-intersection constant specializes in codimension two to \eqref{eq:constant}. At $n=2$, its formal value $36/7$ fails for surfaces, as the following example shows.
Take distinct complex numbers $\lambda_1,\ldots,\lambda_4$ and the homogeneous equations
\[
f=\sum_{i=1}^4x_i^5,\qquad g=\sum_{i=1}^4\lambda_ix_i^5.
\]
The finite surjective map $(x_1,\ldots,x_4)\mapsto(x_1^5,\ldots,x_4^5)$ pulls back two independent linear equations, so the common zero set has dimension two. The two equations therefore form a regular sequence. If their Jacobian rows were dependent at a nonzero common zero, all nonzero coordinates would have the same coefficient $\lambda_i$. Distinctness forces at most one nonzero coordinate, which is incompatible with $f=0$.
The complete intersection is thus isolated, and its embedding is minimal since the equations have no linear terms.

All weights equal one and ${d_1}={d_2}=5$. With $Q(t)=(t-1)^4$, Lemma~\ref{lem:Milnor} gives
\[
\mu=5\cdot4\cdot4^3-4^4=1024.
\]
The cutoff is $a=6$. From \eqref{eq:hilbertgenus} and $H_R(t)=(1-t^5)^2/(1-t)^4$,
\[
\pg=\binom{10}{4}-2\binom54=210-10=200.
\]
Hence
\[
1024-\frac{36}{7}\cdot200=-\frac{32}{7}<0,
\qquad 1024>5\cdot200.
\]

\end{document}